\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6in,textheight=8.47in,headheight=22pt,headsep=20pt,footskip=30pt,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{fancyhdr}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{HTML}{132F42}
\definecolor{deep}{HTML}{00665F}
\definecolor{fog}{HTML}{EAF4F2}
\usepackage[colorlinks=true,linkcolor=deep,citecolor=deep,urlcolor=deep,bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={One extra symbol in linear index coding},pdfauthor={},pdfsubject={Finite attainment and asymptotic comparison at broadcast rate three},pdfkeywords={index coding, undecidability, vector linear codes, characteristic sets, network coding}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\renewcommand{\headrulewidth}{0.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{deep}\leaders\hrule height \headrulewidth\hfill}}
\allowdisplaybreaks[1]
\title{One extra symbol in linear index coding}
\date{}
\begin{document}
\thispagestyle{empty}
\noindent{\color{deep}\sffamily\small INFORMATION THEORY\quad / \quad COMPUTABILITY}
\par\vspace{7pt}
\hrule height 0.8pt
\vspace{22pt}
{\raggedright\color{ink}\fontsize{26}{31}\selectfont\bfseries
One extra symbol\\in linear index coding\par}
\vspace{9pt}
{\noindent\large\color{deep}Finite attainment and asymptotic comparison at broadcast rate three\par}
\vspace{22pt}
\noindent{\sffamily\bfseries Abstract}\par\smallskip
\noindent
We construct directed single-unicast index coding instances with optimal
linear broadcast length either $3t$ or $3t+1$ at every message width $t$
over every finite field. The asymptotic broadcast rate is three even for
unrestricted codes. Deciding whether a finite linear code ever saves the
extra symbol is complete for computably enumerable sets. For a deterministic
two-counter program in our normal form that halts after $T$ steps, the first attaining
width in our reduction is $(T+1)(T+2)$, and every larger width works.
If the program runs forever, the extra symbol is always necessary.

The attaining widths, with zero adjoined, can form any additive submonoid
of the nonnegative integers. For any computably enumerable set of primes we construct a single graph
whose attaining characteristics are exactly that set. Deciding whether each finite field admits an attaining width
is $\Pi^0_2$-complete.

A separate construction makes equality of the limiting linear broadcast cost
to three undecidable even when finite attainment is excluded throughout.
Three is the first undecidable integer threshold for this comparison.
The reductions use at most three unknown interfering messages per
receiver and at most four interference uses per message. They rest on a
quantitative translation between matrix equations with small rank errors
and codes with small excess length. We give exact transfers to network
coding and multiple descriptions.
\par\vspace{17pt}
{\small\noindent\textbf{2020 Mathematics Subject Classification.}
94A15, 03D25, 94B05, 68Q17.\par
\par}
\clearpage
\tableofcontents

\section{Introduction}

Suppose a broadcaster can send $t$ symbols to each of its receivers
using $3t+1$ symbols in total. Each receiver knows some of the other
messages. Suppose also that three of the receivers know none of one
another's messages. Then $3t$ symbols are necessary, and the limiting
broadcast cost per message symbol is exactly three. How hard is it to
decide whether the last symbol can ever be saved?

For each prescribed finite field, a proposed answer of yes can be
checked by finite linear algebra once a block length and an encoder
are supplied. An answer of no concerns every block length. The
difference is already visible in the following two possible tables
of optimal lengths.
\[
\begin{array}{c|rrrrrrrc}
 t&1&2&3&4&5&6&7&\cdots\\ \hline
 \text{first instance}&4&7&10&13&16&18&21&\cdots\\
 \text{second instance}&4&7&10&13&16&19&22&\cdots
\end{array}
\]
The first instance saves one symbol from width six onward. Use the monoid generated by $6,7,\ldots,11$ in Theorem~\ref{ex:spectrum}. The second
never does. Both are realized by constructions below, with the same
table over every finite field. Replacing six by a sufficiently late
cutoff can make discovery by search take longer than any proposed
computable bound in the number of messages. The small discrepancy
between the two rows is the entire issue. In particular the convergence
estimate $0\le b_F(G,t)/t-3\le1/t$ is known before the search starts.

\subsection{Results and their scope}

A directed side-information graph $G$ has one independent message
per vertex. The receiver at a vertex wants its own message and knows
the messages at its out-neighbors. We write $b_F(G,t)$ for the
minimum number of field symbols broadcast by a linear encoder with
$t$ symbols per message and exact decoding. A missing arc between
distinct vertices means interference. The central constructions have
at most three missing outgoing arcs and four missing incoming arcs
per vertex. The side-information graph itself is dense.

\paragraph{Exact lengths.}
Theorem~\ref{ex:exact} constructs, from a two-counter program $P$ on
empty input, a graph $G$ whose length function over \emph{every} finite field is
\[
 b_F(G,t)=3t+\mathbf1_{\{t<m(P)\}},\qquad
 m(P)=
 \begin{cases}
 (T+1)(T+2)&\text{if the program halts in $T$ steps},\\
 \infty&\text{otherwise}.
 \end{cases}
\]
Here the program is in a specified instruction model with zero counters
at acceptance. The length function encodes the entire running time
up to this explicit change of scale. Consequently finite attainment
is complete for computably enumerable (c.e.) sets, already
on inputs with the displayed promise. Even if a computable bound is
required to hold only when a successful width exists, no such bound
in the graph size is possible.

\paragraph{Width and field dependence.}
Combining successful codes shows that their widths form, after
adjoining zero, an additive monoid. Theorem~\ref{ex:spectrum} realizes
every such monoid with a one-symbol loss off it and graph size linear
in the total binary length of a list of generators. Even when the
first attaining width is given, the eventual period need not be
computable from the graph (Theorem~\ref{ex:period}).
Theorem~\ref{th:primes} instead varies the characteristic. It realizes
every c.e.\ set of primes as the characteristics admitting some
successful width. In particular the arithmetic complexity depends
on the order in which a field and a width must be chosen.

\paragraph{Comparison of limits.}
On a separate family we exclude exact attainment everywhere.
Every block costs between $3t+1$ and $4t$. Either the normalized
costs approach three uniformly in the field, or their infimum is
strictly above three even if the field is allowed to vary.
Theorem~\ref{asym:main} excludes even a c.e.\ separator in the
indicated direction. Theorem~\ref{asym:complete} gives a decidable
family on which equality to three is co-c.e.-complete. The positive
separation in the other case depends on the instance. This does
not prove hardness for a constant approximation factor or
noncomputability of the real-valued broadcast rate.

At threshold two the alignment criterion of \cite{BKL,MCJ} gives a
polynomial-time decision. We prove an exact worst-case first width
in Theorem~\ref{asym:width}. Together these results locate the first
undecidable \emph{integer} threshold for linear asymptotic cost. The
status of intervening rational thresholds is a separate question.

\begin{center}
\small
\begin{tabular}{@{}p{.51\linewidth}p{.235\linewidth}l@{}}
\toprule
Decision on the specified inputs & Complexity & Result\\
\midrule
Ever attain over a specified field & c.e.-complete & \ref{ex:exact}\\
One width works over all fields & c.e.-complete & \ref{th:quantifiers}\\
Every field has a working width & $\Pi^0_2$-complete & \ref{th:quantifiers}\\
Limit three on the decidable family & co-c.e.-complete & \ref{asym:complete}\\
Limit at most two on arbitrary graphs & polynomial time & \ref{asym:two}\\
\bottomrule
\end{tabular}
\end{center}

The first three rows have known limiting rate three and refer only
to finite linear attainment. In the fourth row all finite blocks
miss three. The last row also has an unrestricted interpretation.
The distinctions prevent the table from assigning incompatible
complexities to a single predicate.

\subsection{Why the reduction preserves one symbol}

The construction has two parts that can be checked separately. First,
an equation between matrices is encoded by an incidence of subspaces.
In a suitable coordinate frame, three of the subspaces span a space of
dimension exactly
\[
                  2t+\operatorname{rank}(A-B).
\]
A fresh receiver facing them needs a complementary $t$-space. It
can use one extra ambient coordinate when the residual has rank one.
Different receivers can use the \emph{same} extra coordinate since
they do not interfere with one another. This explains why the relevant
quantity is the maximum residual rank over the equations. Summing
those ranks would destroy the promise. In the reverse direction we
control errors when repeated occurrences are reconciled and when
coordinates are put into standard form. The constants are independent
of the field and width.

The second part constructs matrix equations with no finite solution but
with rank-one errors in every dimension. An elementary centralizer
argument rules out a solution. A truncated shift gives the approximate
solutions. A projection then lets a different system occupy a direct
summand. In an exact solution the shift summand must have dimension
zero. For an approximate solution it can take the whole space.
This converts arbitrary exact solvability in dimension $t$ into the
specific choice between lengths $3t$ and $3t+1$.

The asymptotic argument uses the same subspace construction in a
different way. It asks whether matrix relations admit errors of
normalized rank tending to zero. Permutations approximately satisfying
a group presentation give codes on one side. On the other side a
finite word derivation bounds the accumulated rank error and supplies
a strictly positive lower bound. The two mechanisms are useful
precisely because the dimension-preserving and quantitative estimates
are proved for the same graph.

\subsection{Relation to earlier work}\label{sec:prior}

\paragraph{Broadcast cost and alignment.}
Birk and Kol's broadcast model \cite{BK} and the minrank formulation
of Bar-Yossef, Birk, Jayram and Kol \cite{BBJK} are starting points
for index coding. The difference between a scalar transmission and
a long block is central in \cite{Alon,BKL,Survey}. For networks
with very few receivers, exact finite and asymptotic questions can
often be solved together \cite{Ong}. We instead let the number of
receivers grow and bound the number of unknown messages per receiver.
For undirected graphs the normalized block minrank formulation is
closely related to the fractional Haemers bound \cite{BukhCox}. Our
digraphs have directed side information, and we do not infer the same
hardness for undirected graphs.

The alignment viewpoint in \cite{MCJ,Jafar} gives a convenient way
to see the threshold at two. At symmetric rate $1/3$, Lalitha and
Krishnan \cite{RateThird} study feasibility and obstructions for
assignments of vectors. We need a construction that represents whole
matrix algebras at this rate, with the width free to increase.
The separation between linear and nonlinear index coding in
\cite{LS} is one reason to specify the class of encoders throughout.
In particular, undecidability of linear attainment alone gives no
obstruction to an optimal nonlinear finite code.

\paragraph{From network problems to algebra.}
The relationships among index coding, networks and matroids have
been developed in \cite{ESG,EEL}. Discrete polymatroids provide
descriptions of vector solvability in \cite{MR,TR}.
Dougherty, Freiling and Zeger \cite{DFZ} encode polynomial conditions
by network solvability. Connelly and Zeger \cite{CZ} show the role of
noncommutative alphabets in vector coding. Das and Rai study which
message dimensions admit solutions and how field characteristics
interact with dimension \cite{DRdim,DRchar,DRvary}. In particular
requiring divisibility of the message dimension has a precedent in
network coding. We allow arbitrary additive monoids and control
the excess length at every excluded dimension. For the dependence
of representation problems on characteristic see also \cite{CharMatroids}.

The constructions of K\"uhne, Pendavingh and Yashfe \cite{KPY}
give a direct geometric route from algebra to multilinear matroids.
K\"uhne and Yashfe prove undecidability for multilinear
representability \cite{KYarr} and develop connections to finite
groups, entropy and almost multilinear representation in \cite{KY}.
A matroid specifies ranks of all subsets. We can leave most ranks
unspecified. Our tests concern a small collection of triples and
allow degeneracies, including coincident wire values. For the
one-symbol result it is crucial to have a construction that takes
every approximate solution with residual ranks at most one to
a broadcast with at most one extra symbol, regardless of the number
of equations.

\paragraph{Undecidability and the closest comparison.}
Li \cite{Li} establishes undecidability results for network coding
and conditional information constraints. Yashfe \cite{Yashfe} treats
recognition of limits of entropy functions. Riis \cite{Riis} obtains
a one-unit change of complexity for a dispersion problem in term
coding. There the parameter is a threshold on the number of distinct
outputs. Here the alternatives are two adjacent integer lengths for
every block of a single index coding instance.

The closest comparison is the publicly circulated manuscript
\cite{AnonIndex}. We use the version identified in the bibliography
because both the hypotheses and the conclusion matter. Its Theorem~8
and Section~5.4 address finite zero-error attainment over some
alphabet with arbitrary functions and a supplied integer optimum.
Its fixed-threshold result in Sections~5.6--5.8 uses a sofic group
to treat thresholds $k\ge6$. Its negative case excludes even
unrestricted rate $k$. We adopt the idea of using approximate
permutations of a group with undecidable word problem. We obtain
threshold three for vector-linear codes, with a negative conclusion
only for linear encoders. Our first family instead has a known
unrestricted asymptotic optimum of three and an exact length
alternative at \emph{every} width over \emph{every} finite field.
In particular one extra symbol here is one scalar of the base field,
even for very large blocks.

The reduction to a network with a central cut and the system of
descriptions indexed by arcs are prior constructions
\cite{AnonIndex,AnonMulti}. Section~\ref{sec:transfers} develops
their integer-budget consequences, including a characterization of
all individual arc budgets for a fixed common map. We include the
short storage argument to relate the results to
\cite{Storage,TwoSided}. None of the proofs below assumes a threshold
or undecidability theorem from the two anonymous manuscripts.

\section{Model and elementary bounds}\label{sec:model}

Let $G$ be a finite loopless directed graph on $\{1,\ldots,n\}$.
At vertex $i$ the out-neighborhood $N_i$ lists known messages, and
\[
 I_i=\{1,\ldots,n\}\setminus(N_i\cup\{i\})
\]
lists interferers. In particular a missing arc $i\to j$ contributes
one use of message $j$ as interference. For an encoder over a finite
field $F$ of order $q$, message $i$ is a column $x_i\in F^t$.
All tuples are possible. The transmitted column is
$\sum_j P_jx_j$ in $F^\ell$, and receiver $i$ must recover $x_i$
from this column and $(x_j)_{j\in N_i}$. Write $b_F(G,t)$ for the
minimum $\ell$. The number of scalar symbols counts actual coordinates,
including when we implement an extension-field code over the base
field. The intended meaning of rate three is a broadcast cost of
three, or a symmetric message rate of $1/3$.

\begin{proposition}\label{prop:basic}
Put $b_F(G,0)=0$. Then
\[
 \beta_F(G)=\lim_{t\to\infty}\frac{b_F(G,t)}t
           =\inf_{t\ge1}\frac{b_F(G,t)}t,\qquad
 \beta_{\rm lin}(G)=\inf_{F\ {\rm finite}}\beta_F(G).
\]
At fixed characteristic all $\beta_F(G)$ agree.
\end{proposition}
\begin{proof}
Sending the two parts of each message separately proves subadditivity
in $t$. For any $u>0$ write $t=ku+r$ with $0\le r<u$. Concatenation
and sending the remainder uncoded give $b_F(G,t)\le k b_F(G,u)+nr$.
Divide by $t$ and take the upper limit, then the infimum over $u$.
The lower limit is at least this infimum. Restriction of scalars
to the prime field preserves normalized length and extension of
scalars preserves the decoding identities, using
Lemma~\ref{geom:decoding} below. These two inequalities prove the
last claim.
\end{proof}

Write $\beta(G)$ for unrestricted asymptotic broadcast cost with
binary messages and zero error. Binary messages of length $m$ need
not be sent by a linear map. As before the limit exists by
concatenation. This cost is unchanged for any fixed alphabet size
$q\ge2$ when both messages and lengths are measured in its symbols.
Indeed, for a $q$-ary code of width $u$ and length $v$ use $k$
independent copies. Inject $\lfloor ku\log_2 q\rfloor$ bits per
message into the resulting $q$-ary words and send the output in
$\lceil kv\log_2 q\rceil$ bits. The ratio tends to $v/u$, and the
reverse conversion exchanges the alphabets. In particular
$\beta(G)\le\beta_{\rm lin}(G)$.

\begin{lemma}[Acyclic-set bound]\label{lem:mais}
Let $\operatorname{MAIS}(G)$ be the largest cardinality of a set
inducing an acyclic subgraph. Then
\[
 \operatorname{MAIS}(G)\le\beta(G)\le\beta_{\rm lin}(G)
 \le\beta_F(G)\le b_F(G,t)/t\le n.
\]
The first inequality still holds with vanishing average error on
independent uniform messages, for each fixed graph.
\end{lemma}
\begin{proof}
Supply all messages outside an acyclic set of size $h$ to a single
observer. A sink in the set has all its side information outside.
Decode it, remove it, and repeat. For each fixed outside tuple at
most one internal tuple per broadcast can be jointly correct.
Thus for $q$-ary length $\ell$ and width $t$ the probability of
success on the set is at most $q^{\ell-ht}$. The union bound over
the fixed set makes this probability tend to one if each receiver's
error vanishes. All other inequalities follow from the definitions
and uncoded transmission.
\end{proof}

\paragraph{Computability conventions.}
All data for finite graphs, finite fields and integer widths are
given by ordinary finite strings. A c.e.\ set is one whose members
can be listed by an algorithm, equivalently one recognized by an
algorithm allowed to run forever on nonmembers. A many-one reduction
is a total computable map preserving the truth of membership in both
directions. Completeness on a promise means that the map always
lands inside the promise and a recognizer is required to be correct
there. A co-c.e.\ set has c.e.\ complement. A $\Pi^0_2$ predicate
has form $\forall j\,\exists s\,P(x,j,s)$ with $P$ decidable,
and $\Sigma^0_1$ denotes the c.e.\ predicates. We make no assertion
of polynomial running time for an arbitrary computable reduction.

For comparison, the general predicate $\beta_F(G)\le3$ is in
$\Pi^0_2$. For every $k>0$ ask for a width and encoder of cost less
than $3+1/k$. The same upper bound holds for $\beta_{\rm lin}$
by including the field in the witness. The co-c.e.\ classification
below refers to an explicitly decidable family with more structure.

\section{From matrix equations to index coding}
\label{geom:section}

We encode a matrix by a subspace of the broadcast space. Three message
widths suffice for all the arithmetic operations, with no restriction on
the ranks of the matrices involved. The additional broadcast length pays
for discrepancies at the equality tests. Conversely, a small excess in
the broadcast length allows us to recover a single assignment that
approximately satisfies all the tests at once.

Two ingredients guide the construction. The subspace criterion for
decoding is the vector version of the interference alignment formulation
used for rate $1/3$ in \cite{RateThird}. Arithmetic by intersections is
in the tradition of von Staudt constructions, including the matrix
constructions for multilinear matroids in \cite{KPY}. Here we specify
only certain incidences and direct sums. This freedom allows intermediate
points to coincide. It also lets us implement the specifications with
few missing arcs at each vertex.

\subsection{The quantitative statement}

Let $C$ be a finite acyclic circuit with matrix variables, constants
$0,1$, binary gates $+,-,\cdot$, and a list of equality tests between
wires. A test has no output. In particular, a wire used on one side of
a test keeps its own value in every subsequent operation. Over $F$ at
width $t$ the variables range over $M_t(F)$ and the unit is the identity
matrix $I_t$. Integer scalar multiples can be generated by doubling,
addition and subtraction. An inverse can be specified using another
variable and product tests against the unit.

For an assignment $x$ to the variables evaluate all gates exactly.
If $A=B$ is a test, its residual is $A(x)-B(x)$. Put
\[
 d_C(x)=\max_{A=B\text{ in }C}\operatorname{rank}(A(x)-B(x)),
 \qquad
 d_C(F,t)=\min_x d_C(x).
\]
The empty maximum is zero. Even over an infinite field the minimum is
attained, since the possible defects belong to $\{0,\ldots,t\}$.

Write $r$ for the number of variable and gate wires together, $g$ for
the number of gates and $e$ for the number of equality tests. The two
constant wires are separate from these $r$ wires. We count the size of
a circuit by the number of variables, gates and tests, allowing access
to earlier wires by index. In stating graph sizes we count vertices and
missing side-information arcs. Listing all the side information itself
can cost quadratically more.

\begin{theorem}[Matrix equations at a fixed width]\label{geom:compiler}
From $C$ one can construct a directed single-unicast instance $G_C$
and a positive integer $K_C$ with the following properties.
\begin{enumerate}
\item The instance has $O(1+r+e)$ vertices and missing arcs,
$\operatorname{MAIS}(G_C)=3$, and
\[
 |I_i|\le 3,\qquad |\{i:j\in I_i\}|\le 4
\]
for every receiver $i$ and every message $j$, respectively.
\item For every finite field $F$ and every positive integer $t$,
\begin{equation}\label{geom:comparison}
 3t+\left\lceil\frac{d_C(F,t)}{K_C}\right\rceil
 \ \le\ b_F(G_C,t)\ \le\ 3t+d_C(F,t)\ \le\ 4t .
\end{equation}
More precisely, an assignment of defect $d$ gives a broadcast of
length $3t+d$. From any linear encoder of length $3t+d$ permitting
exact decoding one can extract an assignment of defect at most $K_Cd$.
\end{enumerate}
Both constructions use only linear algebra over the given field.
Neither changes the width. In particular $b_F(G_C,t)=3t$ if and only
if the equations have a solution in $M_t(F)$.
\end{theorem}

We will give an explicit $K_C$ in \eqref{geom:constant}. In a circuit
with sharing it can depend on the size of the expressions obtained by
expanding the gates into formulas. The graph itself uses the original
circuit with all its sharing.

\subsection{Subspaces and the effect of changing representatives}

Write $L$ for the broadcast length and $E=F^L$. For an encoder written
in blocks as $\sum_i T_i x_i$, let $P_i=\operatorname{im}T_i$.
Throughout, a point means a subspace of dimension $t$. A direct list of
points is one whose sum is direct.

\begin{lemma}[Decoding criterion]\label{geom:decoding}
An exact decoder at each receiver exists if and only if every $P_i$
is a point and
\begin{equation}\label{geom:criterion}
 P_i\cap\sum_{j\in I_i}P_j=0
 \qquad\text{for all }i .
\end{equation}
Conversely, any assignment of points satisfying
\eqref{geom:criterion} gives a linear broadcast of length $L$ with
linear decoders.
\end{lemma}

\begin{proof}
Holding all other inputs fixed shows that $T_i$ must be injective.
If a nonzero $T_i u$ belongs to the interference sum, changes to the
interfering messages can cancel it. The two resulting inputs have the
same broadcast and the same side information at $i$, with different
demanded words. This precludes even a nonlinear exact decoder.

For the converse choose a basis of each $P_i$ as the columns of $T_i$.
Receiver $i$ subtracts the contributions of its known messages. On
$P_i+\sum_{j\in I_i}P_j$ it can apply the inverse of $T_i$ on $P_i$
and zero on the other summand. This map extends linearly to $E$.
\end{proof}

For two points put
\[
 \delta(P,Q)=t-\dim(P\cap Q)=\dim(P+Q)-t.
\]
Our estimates charge only changes of subspaces. The choice of a basis
for any one encoder block is immaterial.

\begin{lemma}[Distance estimates]\label{geom:distance}
The function $\delta$ is a metric on the points of $E$. For two lists
of the same length we have
\begin{equation}\label{geom:sumchange}
 \left|\dim\sum_i P_i-\dim\sum_i Q_i\right|
 \le \sum_i\delta(P_i,Q_i).
\end{equation}
Suppose $U,V$ are subspaces of dimension $2t$ and
$\dim(U\cap V)=t$. If a point $P$ satisfies
\[
 \dim(P+U)\le 2t+c,\qquad \dim(P+V)\le 2t+c',
\]
then $\delta(P,U\cap V)\le c+c'$.
\end{lemma}

\begin{proof}
The subspaces $P\cap Q$ and $Q\cap R$ of $Q$ intersect in
codimension at most $\delta(P,Q)+\delta(Q,R)$. Their intersection is
contained in $P\cap R$, proving the triangle inequality. The other
metric properties follow from equal dimensions. The sum of the spaces
$P_i\cap Q_i$ has codimension at most the displayed right hand side in
each of the two sums in \eqref{geom:sumchange}. For the last assertion
the subspaces $P\cap U$ and $P\cap V$ have codimensions at most $c,c'$
in $P$. Their intersection proves the claim.
\end{proof}

\subsection{Implementing a finite diagram}

A diagram has finitely many point names and two types of requests.
At length $3t$ their intended meanings are
\[
\begin{array}{ll}
 \mathrm{Direct}(P,Q,R) & \dim(P+Q+R)=3t,\\
 \mathrm{Line}(P,Q,R)   & \dim(P+Q+R)\le 2t .
\end{array}
\]
Names in a line request may repeat. We speak of the line through
$P,Q$ when $P,Q$ are direct, in which case the line request means
containment in their $2t$-dimensional sum. No inference of containment
in this sum will be made without directness.

\paragraph{Occurrences.}
Each request gets its own message occurrences, distinct even when their
names agree. An interference set not assigned in the construction is
empty. In a direct request take four occurrences $P_1,P_2,Q,R$ of
names $P,P,Q,R$ and set
\[
 I_Q=\{P_1\},\qquad I_R=\{P_2,Q\}.
\]
We use the same symbols for message indices and their spaces when the
meaning is clear. In a line request take three occurrences $P,Q,R$
and a new message $Z$ with
\[
 I_Z=\{P,Q,R\}.
\]
The message $Z$ has no other use. Given the three spaces, its point can
be chosen if and only if their sum has dimension at most $L-t$. Indeed
a complement then contains a $t$-space. A separate choice can be made
for each request.

Every ordinary occurrence has been used as an interferer at most once.
Using two occurrences of $P$ in a direct request makes this bound possible. They give the desired directness when the occurrences of a name
have equal spaces. We now enforce this equality within the remaining
degree budget.

\paragraph{Copies with at most four uses per message.}
Fix one name with $n$ occurrences $P_1,\ldots,P_n$, ordered
arbitrarily. The numbering here refers to this ordering of the
occurrences of the name. Add $n+1$ fresh messages $R_0,\ldots,R_n$
with empty interference sets. For $1\le i\le n$ add three more
messages $A_i,B_i,C_i$ and set
\begin{equation}\label{geom:links}
\begin{aligned}
 I_{A_i}&=\{R_{i-1},P_i,R_i\},\\
 I_{B_i}&=\{A_i,R_{i-1},P_i\},\\
 I_{C_i}&=\{A_i,P_i,R_i\}.
\end{aligned}
\end{equation}
All the auxiliary messages used for different names are distinct.
No interference set of an ordinary occurrence has been changed.

\begin{lemma}[Copy estimates]\label{geom:copy}
At length $3t+d$, the constraints \eqref{geom:links} imply
\[
 \delta(R_{i-1},P_i)\le d,\qquad \delta(P_i,R_i)\le d,
 \qquad \delta(P_i,P_j)\le 2|i-j|d .
\]
Conversely, assigning every $P_i$ the same point extends to all these
auxiliary messages for any $d\ge0$.
\end{lemma}

\begin{proof}
The first interference set in \eqref{geom:links} ensures that $A_i$
is disjoint from $R_{i-1}+P_i+R_i$. The second gives
\[
 t+\dim(R_{i-1}+P_i)
 =\dim(A_i+R_{i-1}+P_i)\le 2t+d .
\]
The third gives the same estimate with $R_i$ in place of $R_{i-1}$.
The points $R_i$ are shared by consecutive triples of auxiliary
messages, so the triangle inequality gives the last bound. Conversely
assign every $R_i$ the common point $P$. Choose $A_i$ disjoint from
$P$ and take both $B_i,C_i$ equal to any point disjoint from $P+A_i$.
These assignments satisfy the three interference conditions, including
when $d=0$.
\end{proof}

\paragraph{The lower bound and the graph parameters.}
Add three further messages that interfere pairwise in both directions
and have no other interference relations. They force $L\ge3t$ by
Lemma~\ref{geom:decoding}. To see this, each is disjoint from the sum
of the other two, and the other two are already disjoint. At any
permitted length choose three independent coordinate spaces for them.

\begin{proposition}\label{geom:parameters}
For a diagram with $D_0$ direct requests, $\ell$ line requests and $p$
used point names, set $N=4D_0+3\ell$. The construction uses
\[
 5N+p+\ell+3\quad\text{vertices},\qquad
 3D_0+3\ell+9N+6\quad\text{missing arcs}.
\]
Every receiver has at most three interferers, every message interferes
at most four times, and the side-information graph has maximum induced
acyclic set of size three.
\end{proposition}

\begin{proof}
Besides the $N$ ordinary occurrences there are $N+p$ messages of
type $R_i$, $3N$ messages of types $A_i,B_i,C_i$, one per line
request and the final triple. Each direct or line request costs three
missing arcs, each occurrence costs nine in \eqref{geom:links}, and
the triple costs six. The largest interference set has size three.
An occurrence interferes at most once in its request and three times in
\eqref{geom:links}. Each $R_i$ interferes twice for each adjacent
occurrence. Each $A_i$ interferes at $B_i,C_i$ alone, and the remaining
auxiliaries have no such uses. The final three messages each interfere
twice.

The last triple induces an acyclic set of size three. If four messages
induced an acyclic graph, one of them would be a sink in that graph.
It would lack side information about all three others, which would be
its entire interference set. For $Z$ in a line request the three
occurrences know one another. For $A_i$ the messages $R_{i-1},R_i$
know each other. For $B_i$ or $C_i$ the corresponding $R$ and $P_i$
know each other, since $R$ has empty interference and $P_i$ misses
only ordinary occurrences in its own request. Thus every possible
triple contains a directed two-cycle. This excludes induced acyclic
sets of size four and consequently every larger size.
\end{proof}

\subsection{The arithmetic diagram}

We next give the requests associated to $C$. We describe their exact
geometric interpretation in dimension $3t$. The verification for
encoders in larger dimensions will use the same lists of requests.

\paragraph{A common coordinate system.}
Use the names $H,V,O$ in a direct request. Choose isomorphisms of
these three spaces with $F^t$, in this order, so that we may write
vectors as triples of columns. A point $P$ direct with $H,V$ projects
isomorphically onto the third coordinate, hence has a unique expression
\[
 [A,B]=\{(Au,Bu,u):u\in F^t\}.
\]
Call such a point affine. A direct request on $H,V,P$ imposes exactly
this condition. Use the notation
\[
 X(A)=[A,0],\qquad Y(A)=[0,A].
\]
The point $O$ is $X(0)=Y(0)$. A line request on $O,H,P$ for an affine
$P$ makes it horizontal, of the form $X(A)$. A line request on $O,V,P$
makes it vertical, of the form $Y(A)$.

Introduce an affine horizontal $I$ and an affine vertical $J$.
Require also that both $(I,O,V)$ and $(J,O,H)$ be direct.
Writing $I=X(U)$ and $J=Y(W)$, the extra direct requests state
that $U,W$ are invertible, respectively. Acting by $U^{-1}$ on the
first coordinate and $W^{-1}$ on the second makes
\[
 I=X(I_t),\qquad J=Y(I_t).
\]
These changes preserve all sums, intersections and directness in the
diagram. There is a single choice of coordinates for the whole circuit.

For direct pairs $P,Q$ and $R,S$ we use the notation
\begin{equation}\label{geom:meet}
 T=(P+Q)\cap(R+S)
\end{equation}
to specify two line requests $(P,Q,T)$ and $(R,S,T)$. The notation
will be justified each time by proving that the indicated intersection
has dimension $t$. Then the containment of $T$ in the intersection
forces equality. Introduce a direction $D$ by
\[
 D=(H+V)\cap(I+J).
\]
Here $I,J$ are direct, since their first and second coordinates
separately determine the two parameters in their sum. Setting the
third coordinate of $(u,v,u+v)$ to zero gives
\[
 D=\{(u,-u,0):u\in F^t\}.
\]
In particular this intersection is a point also in characteristic two.

\paragraph{Wires.}
Use $O,I$ for the constants $0,1$. Give each of the other $r$ wires
its own affine horizontal point, with the two corresponding requests.
Thus every wire, including an output of a gate, has its own matrix
before any gate identities are inferred. The notation $X(A)$ for a
wire will refer to this matrix $A$.

\paragraph{Copying a coordinate to the other axis.}
For each gate that needs a vertical copy of a wire $X(B)$, use a new
point defined by
\[
 Y(B)=(X(B)+D)\cap(O+V).
\]
An affine point is direct with any point in $H+V$. Every vector in
$X(B)+D$ has the form $(Bu+v,-v,u)$. The first coordinate vanishes
exactly for $v=-Bu$, giving $(0,Bu,u)$ with unrestricted parameter
$u$. In particular, no injectivity of $B$ is needed.

\paragraph{Addition and subtraction.}
To impose $C'=A+B$ use the vertical copy of $B$ and a new point $T$.
Make the following two intersection specifications, with the existing
wire for $C'$ in the second one.
\begin{align}
 T&=(X(A)+V)\cap(Y(B)+H),\label{geom:addfirst}\\
 X(C')&=(T+D)\cap(O+H).\label{geom:addlast}
\end{align}
The two spaces in \eqref{geom:addfirst} consist of vectors
$(Au,v,u)$ and $(w,Bu,u)$, respectively. Each defining pair is
direct. Their intersection is $[A,B]$, a point. In particular $T,D$
are direct. The vectors of $T+D$ have the form $(Au+v,Bu-v,u)$.
Membership in $O+H$ forces $v=Bu$. This gives $X(A+B)$, so the last
pair of line requests is equivalent to the required identity.

For a subtraction gate $C'=A-B$, use this same list to impose
$A=C'+B$. The gate output already has an affine horizontal point,
and the identity determines its matrix uniquely. This also implements
unary negation with the first wire equal to $O$. The construction
does not borrow an approximate equality test as an intermediate gate.

\paragraph{Ordered multiplication.}
To impose $C'=AB$, again take a vertical copy of $B$. Use a new
direction $D_A$ and the specifications
\begin{align}
 D_A&=(J+X(A))\cap(H+V),\label{geom:dirA}\\
 X(C')&=(Y(B)+D_A)\cap(O+H).\label{geom:product}
\end{align}
The vectors in $J+X(A)$ have the form $(Au,v,u+v)$, with the
parameters recovered from the second and third coordinates. Thus this
pair is direct and its intersection with $H+V$ consists of
$(Au,-u,0)$ for $u\in F^t$. The second coordinate makes this a
$t$-dimensional space even when $A$ has a kernel. It is direct with
$Y(B)$, and a vector of their sum is
\[
 (Av,Bu-v,u).
\]
The last intersection forces $v=Bu$, giving exactly $(ABu,0,u)$.
The order of the two factors is fixed by the direction used in
\eqref{geom:product}.

\paragraph{Equality tests.}
The final test $A=B$ uses the one request
$\mathrm{Line}(X(A),V,X(B))$. We have the exact dimension formula
\begin{equation}\label{geom:test}
 \dim\big(X(A)+V+X(B)\big)=2t+\operatorname{rank}(A-B).
\end{equation}
Indeed the map $(x,y,z)\mapsto x-Az$ is surjective, its kernel is
$X(A)+V$, and it maps $X(B)$ onto the image of $B-A$. This also proves
\begin{equation}\label{geom:horizontal}
 \delta\big(X(A),X(B)\big)=\operatorname{rank}(A-B),
\end{equation}
since both horizontal points lie in $O+H$, disjoint from $V$.

\begin{remark}\label{geom:degeneracies}
The arithmetic uses directness only within the defining pairs in
\eqref{geom:meet}. There is no need for a third point to differ from
the first two. For example when $A=0$ the direction $D_A$ coincides
with $V$, and \eqref{geom:product} still gives $O$. When $A=B$ the
two horizontal points in \eqref{geom:test} coincide. Equal subspaces
can be assigned to distinct message occurrences. The copy constraints
check agreement within a name, and they impose no requirement that
different names have distinct subspaces.
\end{remark}

\subsection{Size and construction of the encoder}

There are five direct requests in the initial frame, on
\[
 (H,V,O),\quad (H,V,I),\quad (H,V,J),\quad
 (I,O,V),\quad (J,O,H).
\]
There are four initial line requests, two for the axes of $I,J$ and
two for $D$. Each further wire uses one direct and one line request.
Each gate uses two line requests for its vertical copy and four more
for its two remaining intersections. We always create private
intermediate names, without reusing directions between gates. Thus
\begin{equation}\label{geom:counts}
 D_0=5+r,\qquad
 \ell=4+r+6g+e,\qquad
 p=6+r+2g .
\end{equation}
The six frame names are $H,V,O,I,J,D$. Proposition~\ref{geom:parameters}
now gives the asserted size and degree bounds. All these counts refer
to the construction as given, without removing redundant requests.

\begin{proposition}[From a matrix assignment to a code]\label{geom:upper}
For any $x$ and any $d\ge d_C(x)$ there is an encoder of length $3t+d$
admitting exact linear decoders.
\end{proposition}

\begin{proof}
Identify the sum of the three coordinate spaces with a fixed
$3t$-dimensional subspace of $F^{3t+d}$. Place all the arithmetic
points there, using the exact wire values evaluated from $x$.
Use identical subspaces on all ordinary occurrences of a name and
extend them to the auxiliary messages by Lemma~\ref{geom:copy}.
Every direct request is satisfied. For every line request defining a
point the interfering sum has dimension at most $2t$, by the geometric
computations above. For an equality test that dimension is at most
$2t+d$, by \eqref{geom:test}.

For each line receiver separately, take a point in a complement of its
interfering sum. None of these receivers interferes at any other receiver.
Choose the final three independent points. All conditions of
Lemma~\ref{geom:decoding} are now satisfied. In particular, the
available $d$ coordinates outside the original space may be used at
every equality test. Their cost is governed by the largest individual
residual rank.
\end{proof}

\subsection{Recovering coordinates from a short broadcast}

Suppose we have a linear encoder of length $3t+d$ with exact decoding.
Use the points provided by Lemma~\ref{geom:decoding}. A difficulty
with reading coordinates directly from them is that occurrences may
agree only on subspaces. Also a direct request involves two occurrences
of its first name. We record the losses in three steps. The parameters
in the estimates can exceed $t$. In that case the corresponding
distance estimates are valid but give no restriction.

\paragraph{Choosing one occurrence per name.}
Let $m$ be the largest number of ordinary occurrences of a name.
Select one occurrence for each name and call its space the
representative. Each ordinary occurrence is within distance $2md$ of
its representative, by Lemma~\ref{geom:copy}. For a line request the
interference sum originally has dimension at most $2t+d$, so the
representative sum has dimension at most $2t+d+6md$.

For a direct request use the notation $P_1,P_2,Q,R$ from the graph
construction. Initially $P_1,Q$ are direct and $R$ is disjoint from
$P_2+Q$. Hence
\[
 \dim(P_2+Q+R)=t+\dim(P_2+Q)\ge 3t-2md .
\]
Replacing the three summands by representatives costs at most $6md$
more. Thus with
\[
 \eta=(1+8m)d
\]
every direct request has sum dimension at least $3t-\eta$, and every
line request has sum dimension at most $2t+\eta$.

\paragraph{A common ambient space.}
Replace the representatives of $H,V,O$ by points forming a direct
triple. In detail, keep a basis of $H$, extend it to a basis of $H+V$
using vectors of $V$, and then to a basis of $H+V+O$ using vectors of
$O$. The resulting three independent lists have at most $\eta$ missing
vectors in total compared with lists of length $t$. Complete them
simultaneously to independent lists of length $t$ in $E$. Each new
axis is at distance at most $\eta$ from its old representative.

Let $E_0$ denote their $3t$-dimensional direct sum. Every other
representative meets $E_0$ in codimension at most $d$ in that
representative, since $E_0$ has codimension $d$ in $E$. Extend this
intersection to a point in $E_0$. For this step we have changed each
representative by at most $\eta$, including the frame. Henceforth use
these points in $E_0$ and put
\begin{equation}\label{geom:eps}
 \varepsilon=4\eta .
\end{equation}
Lemma~\ref{geom:distance} gives the following two bounds simultaneously.
\begin{align}
 \dim(P+Q+R)&\ge3t-\varepsilon
       &&\text{for a direct request},\label{geom:almostdirect}\\
 \dim(P+Q+R)&\le2t+\varepsilon
       &&\text{for a line request}.\label{geom:almostline}
\end{align}
The axes themselves are now exactly direct. They give coordinate
projections $\pi_1,\pi_2,\pi_3$ in $E_0$.

\paragraph{Recovering the horizontal matrices and the unit.}
For a horizontal wire with current space $P$, use the requests on
$(H,V,P)$ and $(O,H,P)$. Equations \eqref{geom:almostdirect}
and \eqref{geom:almostline} give
\[
 \dim\ker(\pi_3|_P)\le\varepsilon,\qquad
 \operatorname{rank}(\pi_2|_P)\le\varepsilon .
\]
Intersect $P$ with $\ker\pi_2$ and there take a complement of the
kernel of $\pi_3$ on this intersection. The resulting space $U$
has dimension at least $t-2\varepsilon$. On $\pi_3 U$ the rule
$\pi_3 v\mapsto \pi_1 v$ for $v\in U$ is a well-defined linear map.
Extend it to a matrix $A$ on $F^t$. Its point $X(A)$ contains $U$,
so $\delta(P,X(A))\le2\varepsilon$.

For the point $I$ there is an additional direct request with $O,V$.
It bounds the kernel of $\pi_1$ on $I$ by $\varepsilon$. Pass to a
subspace of the preceding $U$ of additional codimension at most
$\varepsilon$ on which $\pi_1$ is injective. This time the rule on
the third coordinates is injective and can be extended to an
invertible map by completing bases. The resulting horizontal point
is within $3\varepsilon$ of $I$. The vertical point $J$ is treated
by interchanging the first two coordinates, using its additional
direct request with $O,H$.

Normalize the two invertible maps by one common coordinate change as
in the exact diagram. Transform the current points and all their
approximations together. Distances and \eqref{geom:almostdirect}--%
\eqref{geom:almostline} are unchanged. We now have an exact $I=X(I_t)$
and $J=Y(I_t)$ as approximations, each within $3\varepsilon$ of its
current point. We have also assigned a matrix to every wire,
including the gate outputs. Each assigned horizontal point lies
within $3\varepsilon$ of its current point. The constant zero is
represented by the unchanged axis $O$.

These choices were made once for all occurrences and all gates. In
particular both inputs of a multiplication are expressed in the same
normalized coordinates. We have so far made no claim that the assigned
gate outputs equal the values computed from the assigned inputs.

\subsection{Stability of the arithmetic}

In this subsection the \emph{current} point of each name is the one in
$E_0$ satisfying \eqref{geom:almostdirect}--\eqref{geom:almostline}
after the common coordinate change. Points specified by exact formulas
on the assigned matrices will serve as comparison points. All distance
estimates are relative to the current points, so that we can use the
same two inequalities throughout.

\begin{lemma}[An approximate intersection]\label{geom:intersection}
Suppose the two requests in \eqref{geom:meet} satisfy
\eqref{geom:almostline}. Let $P^*,Q^*,R^*,S^*$ be comparison
points at respective distances at most $a_P,a_Q,a_R,a_S$ from the
four defining points. If the comparison pairs are direct and their
two sums intersect in a point $T^*$, then
\[
 \delta(T,T^*)\le 2\varepsilon+a_P+a_Q+a_R+a_S .
\]
\end{lemma}

\begin{proof}
Keep the current $T$. By \eqref{geom:sumchange} we have
\[
 \dim(T+P^*+Q^*)\le 2t+\varepsilon+a_P+a_Q .
\]
The analogous bound for $R^*,S^*$ has error
$\varepsilon+a_R+a_S$. Apply the intersection assertion of
Lemma~\ref{geom:distance} to the two comparison sums.
\end{proof}

\begin{lemma}[Errors at the gates]\label{geom:gates}
The matrices assigned to the wires satisfy the following rank bounds.
\begin{center}
\begin{tabular}{ll}
\hline
Required identity & Upper bound for the rank of the difference\\
\hline
$C'=A+B$ or $C'=A-B$ & $31\varepsilon$\\
$C'=AB$ & $26\varepsilon$\\
$A=B$ at an equality test & $7\varepsilon$\\
\hline
\end{tabular}
\end{center}
\end{lemma}

\begin{proof}
For the direction $D$, use the exact axes and the comparison points
for $I,J$. Lemma~\ref{geom:intersection} gives distance at most
$(2+3+3)\varepsilon=8\varepsilon$ from the direction
$\{(u,-u,0)\}$. We use the same comparison direction in every gate.
For a vertical copy of $B$ the four defining points have errors at most
$3\varepsilon,8\varepsilon,0,0$. Its current point is therefore within
$13\varepsilon$ of $Y(B)$ for the assigned matrix $B$.

For addition, \eqref{geom:addfirst} gives distance at most
$(2+3+13)\varepsilon=18\varepsilon$ from $[A,B]$. Equation
\eqref{geom:addlast} then puts the current output point within
$(2+18+8)\varepsilon=28\varepsilon$ of $X(A+B)$. Its assigned horizontal
point $X(C')$ is within $3\varepsilon$ of the current one.
By \eqref{geom:horizontal} and the triangle inequality,
\[
 \operatorname{rank}(C'-A-B)\le31\varepsilon .
\]
For subtraction apply this estimate to the identity $A=C'+B$.
The residual differs only by a sign from $C'-(A-B)$.

For multiplication, \eqref{geom:dirA} gives distance at most
$(2+3+3)\varepsilon=8\varepsilon$ from the comparison direction $D_A$.
Equation \eqref{geom:product} and the vertical estimate put the current
output point within $(2+13+8)\varepsilon=23\varepsilon$ of $X(AB)$.
The assigned output costs at most a further $3\varepsilon$.
All these applications of Lemma~\ref{geom:intersection} use the
directness and intersection dimensions established in the exact
coordinate calculations. They do not require the current pairs
to have zero intersection.

Finally change the two horizontal points of each test to their assigned
points. Their sum with $V$ has dimension at most
$2t+(1+3+3)\varepsilon$ by \eqref{geom:almostline} and
\eqref{geom:sumchange}. The formula \eqref{geom:test} proves the last
bound.
\end{proof}

\paragraph{Returning to exact circuit evaluation.}
For a wire $Z$ let $u(Z)=0$ on variables and constants and put
\[
 u(Z)=1+u(A)+u(B)
\]
if $Z$ is the output of a gate with inputs $A,B$. Count both inputs
even when they are the same wire. This number is the number of gates in
the formula obtained by expanding $Z$. Put
\[
 W=1+\max_{A=B\text{ in }C}\big(u(A)+u(B)\big),
\]
with empty maximum zero.

\begin{proof}[Completion of the proof of Theorem~\ref{geom:compiler}]
Keep the assigned matrices of the variables and evaluate the original
circuit on them. Denote the assigned and evaluated matrices of wire $Z$
by $Z'$ and $Z^\circ$, respectively. We claim
\begin{equation}\label{geom:evaluation}
 \operatorname{rank}(Z'-Z^\circ)\le31\varepsilon u(Z).
\end{equation}
This holds with zero on the variables and the two constants. Each of
the three operations applied to the assigned inputs differs from its
value on the evaluated inputs by rank at most
\[
 \operatorname{rank}(A'-A^\circ)+\operatorname{rank}(B'-B^\circ).
\]
For addition and subtraction this is subadditivity of rank. For the
ordered product use
\[
 A'B'-A^\circ B^\circ
 =(A'-A^\circ)B'+A^\circ(B'-B^\circ).
\]
Lemma~\ref{geom:gates} contributes at most $31\varepsilon$ to compare
the assigned gate output with its operation on the assigned inputs.
Induction in circuit order proves \eqref{geom:evaluation}.

At a test the evaluated residual consequently has rank at most
\[
 7\varepsilon+31\varepsilon\big(u(A)+u(B)\big)
 \le 31\varepsilon W .
\]
In view of \eqref{geom:eps}, the following integer works for all
fields and widths.
\begin{equation}\label{geom:constant}
 K_C=124(1+8m)W .
\end{equation}
This proves the extraction assertion with the original defect
parameter $d=L-3t$. Since $d$ is an integer, minimizing over encoders
gives the lower bound of \eqref{geom:comparison}.
Proposition~\ref{geom:upper} gives the upper bound and every matrix
residual has rank at most $t$. Together with
Proposition~\ref{geom:parameters} and \eqref{geom:counts} this proves
the theorem.
\end{proof}

\subsection{Two consequences of the estimates}

\paragraph{Separate errors at individual operations.}
There is another useful measure of defect when a circuit has extensive
sharing. Give each wire its own matrix, with fixed values on the
constants. Charge a residual for every gate as in
Lemma~\ref{geom:gates}, together with the original equality tests.
Let $\widehat d_C(F,t)$ be the least possible maximum of these
ranks. Exact evaluation from any variable assignment shows that
$\widehat d_C(F,t)\le d_C(F,t)$.

\begin{corollary}\label{geom:local}
For the same graph, with no change of vertices or arcs,
\[
 3t+\left\lceil\frac{\widehat d_C(F,t)}{124(1+8m)}\right\rceil
 \le b_F(G_C,t)\le 3t+\widehat d_C(F,t).
\]
\end{corollary}

\begin{proof}
Lemma~\ref{geom:gates} gives the lower bound before any re-evaluation
of the circuit. For the upper bound use the assigned matrix of each
wire at every occurrence. For each gate construct its intermediate
points exactly from the assigned inputs of the corresponding
intersection construction. For subtraction use $C',B$ as the inputs
of the addition construction and $A$ as its tested result.

The last intersection of an addition gate uses the two planes
$T+D$ and $O+H$. The assigned result $X(C')$ always lies in $O+H$.
The map
\[
 (x,y,z)\longmapsto x+y-(A+B)z
\]
is surjective with kernel $T+D$, and its restriction to $X(C')$
has rank $\operatorname{rank}(C'-A-B)$. Thus the excess above $2t$ in
the remaining line request is exactly the rank of the gate residual.
For multiplication use instead
\[
 (x,y,z)\longmapsto x+Ay-ABz.
\]
Its kernel is $Y(B)+D_A$, as follows by inserting $(Av,Bu-v,u)$.
The excess is $\operatorname{rank}(C'-AB)$. The equality requests
already have this interpretation by \eqref{geom:test}. Consequently
the same complement choices as in Proposition~\ref{geom:upper}
work with an excess equal to the largest local residual rank.
\end{proof}

\paragraph{Uniformity in width and field.}
Fix the circuit $C$. For any sequence of positive widths $t_i$ and
finite fields $F_i$, Theorem~\ref{geom:compiler} gives
\[
 \frac{b_{F_i}(G_C,t_i)}{t_i}\longrightarrow 3
 \quad\Longleftrightarrow\quad
 \frac{d_C(F_i,t_i)}{t_i}\longrightarrow 0 .
\]
In particular the forward implication extracts assignments over
the very fields appearing in the sequence. No extension fields or
subsequences of widths are needed. If the widths stay bounded, the
integer defects must eventually vanish. If the fields and widths vary
without bound, the same constant \eqref{geom:constant} still applies.

For a fixed field set $\Delta_F(C)=\inf_{t\ge1}d_C(F,t)/t$.
Taking infima in \eqref{geom:comparison} gives
\[
 \frac{\Delta_F(C)}{K_C}\le \beta_F(G_C)-3\le\Delta_F(C).
\]
The same inequalities hold after taking the infimum over finite
fields on all three sides. These comparisons explain why exact matrix
solutions govern finite attainment, whereas small normalized ranks
already govern the limiting cost.

\section{An exact threshold with one spare symbol}\label{ex:section}

The extra symbol can disappear forever at a width determined by a
halting time. We first give two tools for controlling the dimensions
of matrix solutions. One of them allows us to insist that a matrix be
nonzero even when its rank is an arbitrarily small fraction of the
dimension.

For a system \(C\) of matrix equations as in
Theorem~\ref{geom:compiler}, put
\[
 {\cal D}_F(C)=\{0\}\cup
 \{t\geq 1:C\text{ has a solution in }M_t(F)\}.
\]
The zero in this set corresponds to the zero vector space, on which
the identity map is zero. At positive widths the identity always
means the full identity matrix unless we explicitly restrict to a
summand. All graphs obtained by applying the construction of Theorem~\ref{geom:compiler} inherit
its two interference bounds and have \(\operatorname{MAIS}=3\).

\subsection{A defect of one and a test for nonvanishing}

\begin{lemma}\label{ex:shift}
There is a fixed system \(S_0\) with \({\cal D}_F(S_0)=\{0\}\)
over every field. At each positive width the minimum of the maximum
residual rank is exactly one.
\end{lemma}

\begin{proof}
Use variables \(S,S',X,A,B\) and the equations
\begin{equation}\label{ex:shift-eq}
\begin{aligned}
 SS'=S'S&=I, & SX&=X^2 S,\\
 AX^2&=X^2A, & (AX-XA)B&=I .
\end{aligned}
\end{equation}
For an exact solution conjugation by \(S\) maps the centralizer of
\(X\) bijectively to that of \(X^2\). The former is a linear
subspace of the latter. Equality of their finite dimensions forces
equality of the two spaces. In particular \(AX=XA\), contradicting
the last equation in positive dimension.

For the upper bound, take a basis \(e_1,\ldots,e_t\), let
\(Xe_j=e_{j+1}\) for \(j<t\) and \(Xe_t=0\), and put
\(Ae_j=\epsilon_j e_j\) with \(\epsilon_j=1\) for odd \(j\) and
zero otherwise. Then \(AX^2=X^2A\) and
\[
 (AX-XA)e_j=(\epsilon_{j+1}-\epsilon_j)e_{j+1}
 \qquad (1\leq j<t).
\]
Both possible coefficients are units, including in characteristic
two. Take \(Be_1=0\) and set
\(Be_{j+1}=(\epsilon_{j+1}-\epsilon_j)^{-1}e_j\).
The product \((AX-XA)B\) fixes \(e_2,\ldots,e_t\) and kills
\(e_1\), giving residual rank one.

Let \(S\) take the ordered basis to the list of odd basis vectors
in increasing order followed by the even ones in increasing order.
The map \(SXS^{-1}\) shifts along this list. It agrees with \(X^2\)
except possibly on the last odd vector, which it sends to the first
even vector if there is one. Thus \(SX-X^2S\) has rank at most
one. Set \(S'=S^{-1}\). This includes \(t=1\), when the only
nonzero residual comes from the last equation.
\end{proof}

\begin{lemma}[Rank factorization]\label{ex:factor}
For \(A_1,\ldots,A_s\in M_t(F)\), the matrices of the form
\(\sum_{i=1}^s U_i A_i V_i\), with the outer factors arbitrary, are
exactly those of rank at most \(\sum_i\operatorname{rank}A_i\).
\end{lemma}

\begin{proof}
Rank subadditivity gives necessity. A matrix of rank \(r\) is a
sum of \(r\) outer products of columns and rows by writing it as a
product through \(F^r\). Partition these products into groups of
sizes at most \(r_i=\operatorname{rank}A_i\). Invertible row and
column operations on \(A_i\) give \(\operatorname{diag}(I_{r_i},0)\).
Sandwich this diagonal matrix between the assigned columns and rows,
padded with zeros to square matrices. Absorb the invertible
operations into the two outer factors.
\end{proof}

\begin{lemma}[Nonzero test]\label{ex:nonzero}
Let \(M\) be a matrix expression in previously specified variables.
At each positive width the condition \(M\ne 0\) is equivalent to the
existence of auxiliary matrices satisfying a fixed number of further
polynomial equations. For any values of the previous variables these
further equations admit an assignment of maximum residual rank at
most one.
\end{lemma}

\begin{proof}
Write the equations of \(S_0\) as \(R_j=0\), with one residual for
each separate equality. Introduce a fresh copy of its variables,
and replace the equations by
\begin{equation}\label{ex:gate}
                  R_j=U_j M V_j
\end{equation}
with separate new factors for each \(j\). If \(M=0\), an exact
solution would contradict Lemma~\ref{ex:shift}. Otherwise use the
assignment constructed in that lemma. Every \(R_j\) has rank at
most one and therefore factors through \(M\) by
Lemma~\ref{ex:factor}. For the unconditional rank bound use the
same assignment with the outer factors zero.
\end{proof}

The separate factors matter. A single nonzero entry suffices to
make every equation exact, with no lower bound on the normalized
rank of \(M\). Throughout, a residual is computed by evaluating a
circuit exactly and comparing its outputs. No approximate equation
is used as an identity inside a later circuit.

\subsection{Combining systems without changing their positive solutions}

\begin{lemma}[Corners]\label{ex:corner}
From systems \(C_1,C_2\) one can form a system \(C_1\boxplus C_2\)
of size linear in their combined size plus one such that
\[
 {\cal D}_F(C_1\boxplus C_2)
   ={\cal D}_F(C_1)+{\cal D}_F(C_2).
\]
The sum on the right consists of all pairwise sums. At any positive
width an assignment to either system extends to the combined system
without increasing its maximum residual rank.
\end{lemma}

\begin{proof}
Rename variables to make them disjoint. Use an idempotent \(E\)
and write \(P_1=E\), \(P_2=I-E\). On side \(i\) require
\(Y=P_iYP_i\) for each variable \(Y\), and replace every occurrence
of the unit by \(P_i\), including the unit in inverse tests. Constants
built from the unit then have the intended value. Since \(P_1P_2=
P_2P_1=0\) and \(P_1+P_2=I\), the two images are complementary.
Every expression on side \(i\) is supported on its image, by
induction over the circuit. Restriction gives a solution there.
Conversely, extend matrices on each summand by zero on the other
one and choose the coordinate projections. This also works when
one summand is zero, which proves the last assertion by assigning
the full space to the specified side.
\end{proof}

\begin{proposition}\label{ex:wrap}
For any system \(C\) there is an effective graph \(H_C\) of size
linear in the circuit size plus one, counting vertices and missing
side-information arcs, with
\begin{equation}\label{ex:penalty}
 b_F(H_C,t)=3t+\mathbf{1}_{\{t\notin{\cal D}_F(C)\}}
 \qquad(t\geq1).
\end{equation}
For every finite field \(F\),
\[
 \operatorname{MAIS}(H_C)=\beta(H_C)=\beta_F(H_C)
   =\beta_{\rm lin}(H_C)=3 .
\]
\end{proposition}

\begin{proof}
Take \(H_C=G_{C\boxplus S_0}\) in Theorem~\ref{geom:compiler}.
Lemmas~\ref{ex:corner} and~\ref{ex:shift} give precisely the old
solution dimensions and maximum residual rank at most one at each
width. The construction gives the upper bound \(3t+1\), the lower bound
\(3t\), and equivalence of the lower value with an exact solution.
Integrality gives~\eqref{ex:penalty}. Dividing by \(t\) settles the
linear rates.

For the unrestricted rate, the three mutually interfering messages
of the construction can be decoded together from the broadcast and all
other messages. For independent uniform binary words of length \(t\),
the conditional entropy of the triple given the other messages is
\(3t\). With joint error probability \(p_t\), the conditional
entropy left after the broadcast is at most \(1+3tp_t\), by first
specifying the error indicator and, on error, the triple. Hence
at least \(3t-1-3tp_t\) broadcast bits are required. The union
bound gives \(p_t\to0\) if each decoder has vanishing error.
The same argument uses the corresponding logarithmic units for
other alphabets. Binary linear codes give the upper bound.
\end{proof}

\subsection{A reduction from finite quotients}

We record the group construction separately. Its positive instances
come with a common width over all finite fields, and its input and
output sizes are directly related.

\begin{proposition}\label{ex:groups}
From a finite group presentation, written with relators as words,
one can construct a graph as in Proposition~\ref{ex:wrap} of size
linear in the presentation length plus one. If the presented group
has no nontrivial finite quotient then the length is \(3t+1\) at
every positive width over every finite field. If it has a nontrivial
finite quotient of order \(d\), then the length is \(3t\) at
every width \(t\geq d\) over every finite field.
\end{proposition}

\begin{proof}
Use matrices \(G_i\) for the generators, require two-sided inverses
with separate variables, and evaluate each relator as an ordered
product equal to \(I\). A nontrivial representation can be required
by the single extra matrix \(M\) defined by
\[
                 M=\sum_i U_i(G_i-I)V_i
\]
together with the test \(M\ne 0\) of Lemma~\ref{ex:nonzero}.
Indeed, choose \(U_i=V_i=I\) for just one generator acting
nontrivially and set the rest to zero. In the opposite direction a
nonzero sum forces a nonidentity generator. The image in
\(\operatorname{GL}_t(F)\) is then a nontrivial finite quotient
when \(F\) is finite.

Given a quotient of order \(d>1\), its left regular action gives
permutation matrices in dimension \(d\) over any field. Distinct
permutations have distinct matrices. A trivial representation on
the remaining \(t-d\) dimensions preserves nontriviality. Apply
Proposition~\ref{ex:wrap}.

There is also a test using just two terms per generator when only
width \(d\) is desired. Require
\(\sum_{i,j} U_{ij}(G_i-I)V_{ij}=I\), where \(1\leq j\leq2\).
A nonidentity generator in the regular action has no fixed points.
Its difference from identity has kernel the vectors constant on
each cycle, of dimension at most \(d/2\) in every characteristic.
Lemma~\ref{ex:factor} gives the required identity. The test via
\(M\ne0\) avoids any rank loss from padding by trivial summands.
\end{proof}

Bridson and Wilton~\cite{BridsonWilton} prove that existence of a
nontrivial finite quotient of a finitely presented group is
undecidable. Thus the proposition already implies undecidability.
We next prove a stronger completeness statement directly, without
assuming any completeness property of the finite quotient problem.

\subsection{Two counters and the first attaining width}

A program has finitely many states, a specified start, one halt,
and nonnegative integer counters. Each nonhalting state either
increments a specified counter and jumps to a prescribed state, or
branches on a specified counter. The zero branch leaves the counter
unchanged and the positive branch decrements it. The next state is
specified separately for the two branches. An unconditional jump
can always be implemented by an increment followed by a decrement.
One step is one executed instruction. All counters start at zero.

\begin{lemma}\label{ex:program}
Halting of deterministic two-counter programs is complete for
computably enumerable sets under computable many-one reductions.
The programs in the reduction halt only with both counters zero.
\end{lemma}

\begin{proof}
Simulation enumerates the positive cases. We recall the universality
argument to specify the conventions, cf.~\cite[Sections 2--3]{SapirMachines}.
For a computably enumerable set and an input, use a Turing machine
which halts exactly on membership, with the input written by a
finite initial routine. Two stacks and a symbol in the control
store the tape to the left of the head, the tape to its right, and
the current symbol. Moving pushes a symbol on one stack and pops
the other, taking a blank when that stack is empty. Code each
stack by a nonnegative counter, with empty stack zero and digit
codes from \(1\) to \(b-1\) for a fixed sufficiently large base
\(b\). The top is the least significant digit. Push replaces \(n\)
by \(bn+d\) and pop uses the quotient and remainder on division
by \(b\). To multiply, transfer units to an empty temporary counter
in groups of \(b\) output units per input unit, then transfer back.
To divide, count modulo \(b\) in the control while emptying the
counter, depositing one temporary unit per complete group. Transfer
the quotient back. The temporary counter is empty again.

To use just two counters for a fixed finite collection of registers
\(r_1,\ldots,r_k\), maintain
\(\prod_i p_i^{r_i}\) in the first and zero in the second, for
distinct fixed primes \(p_i\). Initialize the product to one.
Increment of register \(i\) multiplies by \(p_i\) as above.
Division by \(p_i\) with zero remainder realizes a positive branch
and decrement. With nonzero remainder restore the original value
by multiplication and addition of the stored remainder and take
the zero branch. Each subroutine terminates and consists of the
allowed instructions. Before halting, drain both counters.
Everything is effective in the input.
\end{proof}

The relations below use the counter words of the semigroup
simulation in~\cite[Sections 3 and 5]{SapirMachines}. A left factor
records each step. The initial word is required to be nonzero and
annihilated on the left by that factor. This yields a dimension
lower bound by elementary linear independence. We also force a
square of the same side length, so the construction and the lower
bound agree exactly.

\begin{theorem}[Time and dimension]\label{ex:machine}
Let \(P\) be a two-counter program of the form above, with a
guarantee that a halting run ends with both counters zero. There
is an effective polynomial system \(C(P)\) of size linear in the
number of instructions plus one. Over every field \(F\) it satisfies
\[
 {\cal D}_F(C(P))=
 \begin{cases}
 \{0\}, &\text{if the run is infinite},\\
 \{0\}\cup\{t\geq (T+1)(T+2)\},
   &\text{if the run halts after \(T\) steps}.
 \end{cases}
\]
Here and below the variable \(t\) in a set of dimensions ranges
over integers.
\end{theorem}

\begin{proof}
\emph{Spaces and equations.}
Split the ambient vector space as \(L\oplus R\) using an
idempotent \(E\) with \(L=\operatorname{im} E\) and
\(R=\operatorname{im}(I-E)\). We specify maps between these
spaces as square matrices on the full space, supported by the
respective projections on their target and source. For example
\(Q_q\colon R\to L\) means \(Q_q=EQ_q(I-E)\). Use such a \(Q_q\)
for each state \(q\), including the halt. In addition take
\[
 D\colon L\to L,\qquad J\colon L\to R,\qquad
 a_i,Z_i,\ell_i\colon R\to R\quad(i=1,2).
\]
Require every member of the first triple on \(R\) to commute with
every member of the second. Within each triple impose
\(\ell_i Z_i=0\). There is no commutation requirement between \(a_i\)
and \(Z_i\) on the same counter.

Use the expression
\begin{equation}\label{ex:word}
 W(q,x,y)=Q_q a_1^x Z_1 a_2^y Z_2,\qquad
 W_*=W(q_{\rm start},0,0).
\end{equation}
Zero powers act as the identity on \(R\). Only the expression for
\(W_*\) is needed in the defining circuits. Impose \(DW_*=0\).
For an increment of counter \(i\) in state \(q\) followed by state
\(q'\), impose
\begin{equation}\label{ex:inc}
                    Q_q=DQ_{q'}a_i .
\end{equation}
For a branch with successors \(q_0,q_+\), impose
\begin{equation}\label{ex:branch}
            Q_q Z_i=DQ_{q_0}Z_i,\qquad Q_q a_i=DQ_{q_+}.
\end{equation}
There is no instruction equation at the halt. Complete the system
by imposing
\begin{equation}\label{ex:square}
 \ell_1\ell_2J=JD,\qquad Z_1J=Z_2J,\qquad
 Z_1JW_*=JW_*,\qquad JW_*\ne0 .
\end{equation}
The last condition is implemented by Lemma~\ref{ex:nonzero} on
the full space. No further dimensions are needed. This specifies
a constant amount of data per state plus a constant overhead.

\emph{The clock.}
For a transition from configuration \(u\) to \(u'\),
\begin{equation}\label{ex:step}
                        W(u)=D W(u').
\end{equation}
Indeed, bring the relevant counter block first by cross commutation.
For an increment,~\eqref{ex:inc} inserts one \(a_i\) before the
power already present. For zero the exposed letter is \(Z_i\).
For a positive counter the exposed letter is \(a_i\), and the
second equation in~\eqref{ex:branch} removes exactly one copy.
This argument uses no cancellation of matrices.

Choose \(v\in R\) with \(JW_*v\ne0\). At any reached step \(n\)
write \(w_n=W(u_n)v\in L\), where \(u_n\) is the configuration
then. We have \(Dw_0=0\), \(w_0\ne0\) and \(Dw_n=w_{n-1}\) for
\(n>0\). Every initial segment is independent, since applying
the largest power of \(D\) indexed by a nonzero coefficient of
a dependence leaves just that coefficient times \(w_0\). An
infinite run is impossible in finite dimension. For a run of
length \(T\) this gives \(\dim L\geq T+1\).

\emph{The square lower bound.}
Put \(z=Jw_T\), \(Z=Z_1Z_2\) and
\(h_{ab}=Z\ell_1^a\ell_2^b z\) for \(a,b\geq0\). We claim
\begin{equation}\label{ex:moments}
 h_{ab}=0\ \text{if }a\ne b\text{ or }\min(a,b)>T,\qquad
 h_{TT}=Jw_0\ne0 .
\end{equation}
Each common pair of lowerings passes through \(J\) as \(D\).
If \(a>b\), use \(Z_2\ell_1=\ell_1Z_2\) and \(Z_2J=Z_1J\)
to get
\[
 h_{ab}=Z_1\ell_1^{a-b}Z_2JD^bw_T
       =Z_1\ell_1^{a-b}Z_1JD^bw_T=0.
\]
The reverse case exchanges the indices, using \(Z_1Z_2=Z_2Z_1\).
Equal powers above \(T\) kill \(w_T\), and both \(Z_i\) fix
\(Jw_0\) by~\eqref{ex:square}. This proves~\eqref{ex:moments}.

The \((T+1)^2\) vectors
\[
             \ell_1^a\ell_2^b z\qquad(0\leq a,b\leq T)
\]
are independent. In a dependence choose a nonzero coefficient
indexed by \((a,b)\) of minimum \(a+b\). Apply
\(Z\ell_1^{T-a}\ell_2^{T-b}\). The chosen term gives that
coefficient times \(h_{TT}\). Any other contributing index
\((c,d)\) must satisfy \(c-a=d-b\leq0\)
by~\eqref{ex:moments}. A strict inequality contradicts minimality.
This proves \(\dim R\geq (T+1)^2\). In particular the argument
does not require the \(Z_i\) to be projections in an arbitrary
solution.

\emph{A matching solution.}
Suppose the run halts after \(T\) steps. Give \(L\) basis
\(e_0,\ldots,e_T\) and \(R\) basis \(f_{x,y}\) for
\(0\leq x,y\leq T\). Use
\[
 De_0=0,\qquad De_j=e_{j-1}\ (j>0),\qquad Je_j=f_{j,j}.
\]
The maps \(a_i\) and \(\ell_i\) raise and lower coordinate \(i\)
by one, respectively, sending a vector to zero if the result
leaves the square. Let \(Z_i\) be projection onto the basis vectors
with coordinate \(i\) zero. These maps commute across coordinates
and satisfy \(\ell_i Z_i=0\).

For every state and grid point define
\[
 Q_q f_{x,y}=
 \begin{cases}
 e_{T-r}, &\text{if starting at \((q,x,y)\) reaches the halt}\\
           &\text{with counters zero after \(r\leq T\) steps},\\
 0, &\text{otherwise}.
 \end{cases}
\]
Determinism makes \(r\) unique. In the halt state only \((0,0)\)
is assigned a nonzero vector. The definition concerns all
configurations in the square, including those outside the given
run. A configuration with either coordinate exceeding \(T\)
cannot reach the terminal zero counters within \(T\) steps.
Thus the same rule, extended by zero outside the square on
nonnegative inputs, is valid without a cutoff on the inputs.

For any instruction the value at a configuration is \(D\) times
the value at its successor. In particular a successor needing
exactly \(T\) further steps gives \(De_0=0\). For an increment
at coordinate \(T\), the successor outside the square has value
zero, as required by the truncated raise. For a decrement,
\(Q_q a_i=DQ_{q_+}\) compares the configuration with raised
coordinate to its unraised successor. At the upper boundary the
left side is zero. The successor with coordinate \(T\) requires
at least \(T\) steps to reach zero, so the right side is zero as
well. The zero branch is checked after projection by \(Z_i\).
This verifies~\eqref{ex:inc} and~\eqref{ex:branch} on the entire
basis.

Finally \(W_*\) takes \(f_{0,0}\) to \(e_0\) and kills every
other grid vector. Thus \(DW_*=0\) and \(JW_*\ne0\). Lowering both
coordinates of a diagonal vector agrees with first applying \(D\),
and both \(Z_i\) agree on the diagonal and fix \(f_{0,0}\).
This verifies~\eqref{ex:square}. At a larger width add unused
dimensions to \(L\), extending all the displayed maps by zero
there. Choose the auxiliary matrices of the nonzero test afresh on
the full enlarged space. This proves existence in every required
dimension, including the case \(T=0\) of an immediately halted
program.
\end{proof}

\begin{corollary}[More counters]\label{ex:grid}
For a fixed number \(k\geq1\) of counters, the dimension threshold
in Theorem~\ref{ex:machine} can be taken to be exactly
\(T+1+(T+1)^k\). The halt must still be reached with zero counters.
\end{corollary}
\begin{proof}
Use \(k\) commuting tracks, meaning that operators from distinct
tracks commute. Take \(W(q,x)=Q_q\prod_i(a_i^{x_i} Z_i)\).
Use the same instruction equations, \(DW_*=0\), and impose
\[
  \left(\prod_i\ell_i\right)J=JD,\qquad Z_iJ=Z_1J,\qquad
  Z_1JW_*=JW_*,\qquad JW_*\ne0 .
\]
Keep \(\ell_i Z_i=0\). The clock proof is unchanged. For a tuple
\((n_1,\ldots,n_k)\) of nonnegative integers consider
\[
 \left(\prod_i Z_i\right)
 \left(\prod_i\ell_i^{n_i}\right)Jw_T.
\]
Remove the minimum exponent \(m\) on every track by passing the
common product through \(J\) as \(D^m\). If the remaining powers
are not all zero, an index \(i\) with exponent zero lets us
commute \(Z_i\) all the way to \(J\). Replace \(Z_iJ\) by
\(Z_jJ\) for an index \(j\) with positive exponent. Commuting
\(Z_j\) back to \(\ell_j\) makes the result zero. Thus only equal
exponents at most \(T\) can contribute, and the common exponent
\(T\) gives \(Jw_0\ne0\). The same minimum-total-degree argument
as before proves independence of the full grid of lowerings for
exponents from zero through \(T\). Use the \(k\)-dimensional grid
and its diagonal for the matching construction. The boundary checks
depend only on the changed coordinate and apply verbatim.
\end{proof}

\begin{theorem}[One-symbol attainment]\label{ex:exact}
For the programs of Lemma~\ref{ex:program}, there is a computable map \(P\mapsto H_{C(P)}\) with the structural
bounds and all the rate equalities of Proposition~\ref{ex:wrap}.
For a nonhalting program the length is \(3t+1\) at every positive
width. For a program halting after \(T\) steps it is
\[
 b_F(H_{C(P)},t)=
 \begin{cases}
 3t+1,&1\leq t<(T+1)(T+2),\\
 3t,&t\geq (T+1)(T+2).
 \end{cases}
\]
The alternatives are simultaneous over all finite fields.
For any prescribed finite field, positive-width attainment of
\(3t\) is complete for computably enumerable sets under many-one reductions,
with hardness already on these instances.
\end{theorem}

\begin{proof}
Use Lemma~\ref{ex:program}, Theorem~\ref{ex:machine} and
Proposition~\ref{ex:wrap}. For the enumeration upper bound, at
each width there are finitely many encoder matrices of any given
length, and the column criterion of Lemma~\ref{geom:decoding}
is decidable by elimination. One can check all lengths up to
\(3t\) to determine equality even without the lower-bound promise.
Enumerate widths until equality is found. In the reduction every
input satisfies the structural promise, so no recognition algorithm
for the promise is required.
\end{proof}

\begin{corollary}\label{ex:nobound}
On positive instances there is no computable bound in the number of
vertices on the first attaining width, even for binary codes and
even when attainment persists at every subsequent width over every
finite field.
\end{corollary}

\begin{proof}
Such a bound would make the search in the preceding proof finite.
On the outputs of the reduction, failure of that finite search
would decide nonhalting. Equivalently, the threshold formula would
bound the running time of every halting program in the reduction
by a computable function of the program.
\end{proof}

\subsection{A worked clock with two transitions}\label{sec:workedclock}

Consider a program which increments the first counter, then
branches on it, halting on the positive branch after decrementing.
The zero branch can go to an infinite loop. The run is
\[
 (q_0,0,0)\longrightarrow(q_1,1,0)\longrightarrow(q_h,0,0).
\]
Thus $T=2$. The clock has three independent vectors, but its
dimension alone does not predict the first feasible width. The
two commuting tracks force a further nine independent vectors.
The picture shows the matching representation of the two spaces.

\begin{center}
\begin{tikzpicture}[>=Stealth,x=1cm,y=1cm,
 c/.style={draw=deep,fill=fog,rounded corners=2pt,minimum width=10mm,minimum height=7mm},
 g/.style={draw=ink!55,fill=white,rounded corners=2pt,minimum width=10mm,minimum height=7mm}]
\node[font=\small\sffamily,text=deep] at (-.15,4.2) {Clock $L$};
\node[font=\small\sffamily,text=deep] at (6.4,4.2) {Counter grid $R$};
\foreach \i in {0,1,2}{
 \node[c] (e\i) at (0,1.65*\i) {$e_{\i}$};
 \foreach \j in {0,1,2}{
 \ifnum\i=\j
 \node[c] (f\i\j) at (4.5+1.9*\i,1.65*\j) {$f_{\i,\j}$};
 \else
 \node[g] (f\i\j) at (4.5+1.9*\i,1.65*\j) {$f_{\i,\j}$};
 \fi
 }}
\foreach \i/\j in {2/1,1/0}{
 \draw[->,ink] (e\i)--node[left]{$D$}(e\j);
 \foreach \k in {0,1,2}{
 \draw[->,ink!70] (f\i\k)--node[above,font=\scriptsize]{$\ell_1$}(f\j\k);
 \draw[->,ink!70] (f\k\i)--node[right,font=\scriptsize]{$\ell_2$}(f\k\j);
 }}
\draw[->,deep,densely dashed] (f22)--node[midway,fill=white,inner sep=1pt,font=\scriptsize]{$\ell_1\ell_2$}(f11);
\draw[->,deep,densely dashed] (f11)--node[midway,fill=white,inner sep=1pt,font=\scriptsize]{$\ell_1\ell_2$}(f00);
\node[font=\small,align=center] at (2.15,1.65) {$J e_i=f_{i,i}$\\[4pt]$\ell_1\ell_2 J=JD$};
\end{tikzpicture}
\end{center}

In this model $Z_1Z_2$ singles out the lower left corner.
From $f_{2,2}$ the lowering products visit all nine cells. The point
of the lower bound is that we did not assume the existence of these
cells in an arbitrary representation. For example, to isolate the
coefficient of $\ell_1^2\ell_2 z$ in a relation with no terms of
total degree below three, apply $Z_1Z_2\ell_2$. The indicated term
survives as $Jw_0$. The competing term
$\ell_1\ell_2^2 z$ gives unequal exponents, and the term of degree
four gives an exponent beyond the diagonal. Both vanish by
\eqref{ex:moments}. This is the triangular argument of
Theorem~\ref{ex:machine} in a small example.

The graph from this program has length $34$ at width eleven and
$36$ at width twelve. The latter block is the first optimal one in
the normalized sense. Extending the clock space by a zero direction
gives length $39$ at width thirteen. Merely repeating the first
optimal code would only explain widths divisible by twelve.

\section{Exact width spectra}\label{ex:widths}

We now vary the set of attaining widths. For a graph \(G\) and a
finite field \(F\), define
\[
 {\cal W}_F(G)=\{0\}\cup\{t\geq1:b_F(G,t)\leq3t\}.
\]
On graphs with the lower bound \(b_F(G,t)\geq3t\) this consists
of exactly the equality widths with zero adjoined. The inequality
in the general definition ensures closure under direct sums.
An encoder using fewer than \(3t\) symbols can always be padded
to that length.

\begin{theorem}[Spectra with a short description]\label{ex:spectrum}
For any fixed finite field the possible sets \({\cal W}_F(G)\)
are exactly the additive submonoids of the nonnegative integers.
Every such monoid \(M\) is realized simultaneously over all finite
fields by one graph with the structural and rate properties of
Proposition~\ref{ex:wrap}, having length \(3t+1\) outside \(M\)
and \(3t\) at positive widths in \(M\).
Given positive generators \(d_1,\ldots,d_s\) of \(M\), the graph
can be constructed with
\[
               O\left(1+\sum_{i=1}^s\log_2(1+d_i)\right)
\]
vertices and missing side-information arcs. The empty generator
list represents \(\{0\}\).
\end{theorem}

\begin{proof}
Splitting every message into blocks of widths \(u,v\) and
concatenating their broadcasts proves closure under addition.
This works with arbitrary exact decoders by decoding the blocks
separately. If \(M\ne\{0\}\), let \(m\) be its least positive
element. For each residue modulo \(m\) represented in \(M\), take
the least representative in \(M\). Every element in that class
differs from this representative by a nonnegative multiple of
\(m\). Thus \(m\) and the positive representatives generate \(M\).
This is an existence argument for a finite generating list. It
assumes no access to an algorithm recognizing unoccupied residues.

We describe two realizations by matrix equations. For clarity the
first uses full matrix units. For each \(i\) use variables
\(E^i_{ab}\), \(1\leq a,b\leq d_i\), subject to
\begin{equation}\label{ex:matrixunits}
 E^i_{ab} E^j_{cd} =
 \begin{cases}
 E^i_{ad}, & i=j,\ b=c,\\
 0,&\text{otherwise},
 \end{cases}
 \qquad \sum_{i,a} E^i_{aa}=I .
\end{equation}
The diagonal idempotents sum to the identity and have zero pairwise
products. Their images span the space and form a direct sum, as
seen by applying each idempotent to a putative dependence.
The map \(E^i_{ab}\) restricts to an isomorphism from
\(\operatorname{im} E^i_{bb}\) to \(\operatorname{im} E^i_{aa}\)
with inverse \(E^i_{ba}\), by~\eqref{ex:matrixunits}.
Writing \(r_i\) for the common dimension in family \(i\) gives
\(t=\sum_i d_i r_i\). Conversely, for each \(i\) take \(d_i\)
copies of a space of dimension \(r_i\). Let \(E^i_{ab}\) carry
copy \(b\) identically to copy \(a\), annihilating all other
summands. This proves the equations, allowing zero multiplicities.

For the size bound, we replace the matrix units by successive
doublings of dimensions. Two idempotents \(P,Q\) have the same
rank exactly when one can solve
\begin{equation}\label{ex:equiv}
 U=QUP,\qquad V=PVQ,\qquad VU=P,\qquad UV=Q .
\end{equation}
In fact \(U,V\) then restrict to mutually inverse maps between
the images. Given an isomorphism and its inverse, extend them by
zero on the respective kernels. This works without any condition
on the relative position of the images.

A split of an idempotent \(P\) into \(P',P''\) means
\(P=P'+P''\), both children idempotent, and
\(P'P''=P''P'=0\). Such a split adds ranks by direct sum.
Conversely any decomposition of \(\operatorname{im}P\) into two
summands can be used, extending the coordinate projections by zero
on \(\ker P\). Split \(I\) successively into \(s\) pieces \(P_i\)
using \(s-1\) binary splits if \(s>0\). If \(s=1\) take \(P_1=I\).
For \(s=0\) impose \(0=I\).

Fix a piece \(P_i\) and write \(d=d_i\) in binary. Start with an
idempotent \(B\) of unspecified rank and use \(C=B\) for the
leading digit one. For each subsequent digit \(\eta\) use fresh
idempotents and form
\[
             C'=C+U_0+\eta U_1 .
\]
Require the summands displayed with nonzero coefficient to have
zero pairwise products in both orders, require \(U_0\) equivalent
to \(C\) by~\eqref{ex:equiv}, and for digit one require \(U_1\)
equivalent to \(B\). Omit \(U_1\) for digit zero. Continue with
\(C'\) and at the end require the result to equal \(P_i\). For
\(d=1\) the only requirement beyond idempotence is \(B=P_i\).
Each digit takes a bounded number of operations, tests and variables.
Ranks follow the ordinary integer recursion
\[
       \operatorname{rank}C'=2\operatorname{rank}C+
                                \eta\operatorname{rank}B .
\]
In particular this is valid in characteristic two. Conversely,
if \(\operatorname{rank}P_i=d r\), divide its image into \(d\)
ordered blocks of dimension \(r\). As the binary prefix increases
from \(k\) to \(2k+\eta\), take \(C\) on the first \(k\) blocks,
\(U_0\) on the next \(k\), and \(U_1\) on the next single block
when needed. Extend all projections by zero on the complementary
blocks and on \(\ker P_i\). This realizes every step with the
prescribed equivalences and proves sufficiency for the short
system.

The total size now has the claimed bound. Apply
Proposition~\ref{ex:wrap} once to the resulting system.
\end{proof}

\begin{example}
The generators \(4,7\) give least representatives \(0,21,14,7\)
in residue classes \(0,1,2,3\) modulo \(4\). Indeed the number of
sevens fixes the residue, and adding fours never decreases the
value. The resulting graph first attains at width four, still
requires the extra symbol at width seventeen, and attains at every
width from eighteen onward. These statements hold over every
finite field.
\end{example}

\subsection{Eventual periods and the information in a finite prefix}

For a nonzero additive submonoid \(M\) write \(g=\gcd(M)\), the
greatest common divisor of any positive generating list. Dividing
\(M\) by \(g\) gives a monoid of gcd one. Its residues modulo its
least positive element form an additive submonoid of a finite
cyclic group, hence a subgroup, since each inverse is a nonnegative
multiple of the element. The subgroup is the entire group by
B\'ezout's identity. Taking the maximum of the least representatives
shows that \(M/g\) contains all sufficiently large integers.
Consequently \(M\) eventually consists of exactly the multiples
of \(g\). Its least positive eventual period is \(g\), since any
eventual period must preserve membership at arbitrarily large
multiples of \(g\). The monoid \(\{0\}\) has constant eventual
membership zero.

For a fixed finite field, membership in \({\cal W}_F(G)\) at a
specified width is decidable. Cofiniteness is computably enumerable,
since it is equivalent to containing two consecutive positive
integers. One direction is immediate and the other follows from
the gcd argument. The next theorem shows that even quite detailed
information about an initial segment need not decide the period.

\begin{theorem}\label{ex:period}
Fix \(d\geq2\). On a computable family of graphs as in
Proposition~\ref{ex:wrap}, all fields have the same spectrum and
it is either \(d\mathbb Z_{\geq0}\) or
\[
             d\mathbb Z_{\geq0}\ \cup\ \{t\geq m\}
\]
for some integer \(m>d\). All graphs in this family first attain
at \(d\). Recognizing the cofinite alternative is computably
enumerable and complete for that class on this promise. In particular there is no
algorithm returning the least eventual period or a finite
generating list on this family.
\end{theorem}

\begin{proof}
Insert sufficiently many initial increment and decrement pairs into
the programs of Lemma~\ref{ex:program} to guarantee
\((T+1)(T+2)>d\) on every halting run. Let \(C_d\) be the matrix
system for multiples of \(d\) in Theorem~\ref{ex:spectrum}.
Apply Proposition~\ref{ex:wrap} to \(C_d\boxplus C(P)\).
By Lemma~\ref{ex:corner} and Theorem~\ref{ex:machine}, the spectrum
is exactly \(d\mathbb Z_{\geq0}\) for a nonhalting run and is its
union with the full tail starting at \(m=(T+1)(T+2)\) otherwise.
The inclusion of zero in the first summand ensures that the whole
tail occurs. The enumerability argument above and the reduction give
completeness. The least eventual periods are respectively \(d\)
and one, and taking the gcd of a finite generating list computes
that period.
\end{proof}

There can also be no computable upper bound in the number of
vertices on the conductor of the cofinite instances in this
family. Here the conductor is the least \(c\geq0\) such that
every integer at least \(c\) belongs to the monoid. A bound would
allow a search up to the bound plus \(d\) for a member outside
\(d\mathbb Z_{\geq0}\), deciding which alternative holds. These
statements concern uniform recovery from the graph. When a
generating list is supplied, computing the least representatives
in the occupied residues is a finite task, for instance by
shortest paths in the residue graph with each generator defining
an edge of its own weight.

\subsection{Extension degrees and a quadratic tower}

The short dimension construction in Theorem~\ref{ex:spectrum}
makes its divisibility condition independent of the field.
Extension of scalars also permits spectra that genuinely vary with
the field. For \(F\subset K\) of finite degree \(b\), one always has
\[
 {\cal W}_F(G)\subseteq{\cal W}_K(G),\qquad
 b\,{\cal W}_K(G)\subseteq{\cal W}_F(G),
\]
where \(b\,M=\{bu:u\in M\}\). For the first inclusion, ranks and
the directness tests of Lemma~\ref{geom:decoding} are unchanged by
extension. For the second, express each \(K\)-symbol in an
\(F\)-basis and view the encoder as an \(F\)-linear map, multiplying
both lengths by \(b\). Exact decoding is preserved. In particular
existence of a positive width in \({\cal W}_F(G)\) is invariant within one characteristic,
although the first width can change. Under the lower-bound promise this is equivalent to attaining length \(3t\) at some width.

\begin{proposition}\label{ex:tower}
For \(a\geq0\) put \(N=2^a\). There is a graph with
\(O(1+a)\) vertices and missing side-information arcs satisfying
Proposition~\ref{ex:wrap} such that for all \(b\geq1\)
\[
       {\cal W}_{\mathbb F_{2^b}}(G)
       =\frac{N}{\gcd(N,b)}\mathbb Z_{\geq0}.
\]
\end{proposition}

\begin{proof}
We use the binary self-reciprocal polynomial construction associated
with the transformation \(x\mapsto x+x^{-1}\),
cf.~\cite{MeynGoetz}. Impose
\begin{equation}\label{ex:tower-eq}
     x_a=I,\qquad x_{j+1}=x_j+x_j^{-1}\quad(0\leq j<a),
\end{equation}
including a two-sided inverse variable for every displayed inverse.
We prove both the irreducibility assertion in fields and its
consequence for possibly noncommuting matrices.

In a binary field \(K\) of degree \(n\) write
\(\operatorname{Tr}(z)=\sum_{i=0}^{n-1}z^{2^i}\) for absolute
trace. This linear map takes values in \(\mathbb F_2\) by
squaring. It is nonzero since its defining polynomial is nonzero
of degree less than \(|K|\). The image of \(z\mapsto z^2+z\)
lies in the trace kernel and has codimension one because
\(z^2+z=0\) has two solutions. Thus the image equals the trace
kernel.

Start with \(y=1\) in \(\mathbb F_2\). At each step both \(y\)
and \(y^{-1}\) have absolute trace one. Indeed, under this
hypothesis
\[
                            X^2+yX+1
\]
is irreducible over the current field. Substituting \(X=yz\)
would otherwise give \(z^2+z=y^{-2}\), whose right side has
trace one by invariance under squaring. The two roots in the
quadratic extension are inverses and their sum is \(y\). The
relative trace of either is \(y\), so by trace transitivity their
absolute traces are one. This proves the induction and gives a
tower of degree \(N\) over the binary field.

For a matrix solution over \(\mathbb F_2\) in positive dimension,
the scalars give the initial unital field in the matrix algebra.
Descend from \(j=a-1\) to zero. The matrix \(x_j\) commutes
with \(x_{j+1}\) by~\eqref{ex:tower-eq}, and hence with every
later matrix by the recurrence and commutation with inverses.
It therefore commutes with the field already generated. The
ordinary polynomial algebra over that field can be evaluated at
\(x_j\). Its kernel contains the irreducible quadratic with
\(y=x_{j+1}\), since multiplying the recurrence by \(x_j\)
gives precisely that relation in characteristic two. The induced
unital map from the quadratic field is injective because the
target identity is nonzero. Induction embeds the entire tower.
The underlying binary space is consequently a vector space over
\(\mathbb F_{2^N}\), of binary dimension divisible by \(N\).

Restricting a solution over \(\mathbb F_{2^b}\) to binary scalars
now gives \(N\mid bt\). Conversely the field of size
\(2^{\operatorname{lcm}(N,b)}\) contains both required fields and
has degree \(N/\gcd(N,b)\) over \(\mathbb F_{2^b}\). Multiplication
by the tower elements on copies of this common extension realizes
all the indicated dimensions. The system has linear size in
\(1+a\), so Proposition~\ref{ex:wrap} finishes the proof.
\end{proof}

\section{Which characteristics admit an optimal block?}\label{sec:prime}

A receiver design can have a good block over every field and still have no
single block length that works over all of them. In fact the dependence
on the characteristic is as general as a computable search allows.

For an instance with a lower bound of three write
\[
 \mathcal P(G)=\{p\text{ prime}:\ \exists\,t\ge1,\ b_{\mathbb F_p}(G,t)=3t\}.
\]
This is also the set of characteristics over which some finite field
admits an attaining block. A solution over $\mathbb F_{p^b}$ gives one
over $\mathbb F_p$ at $b$ times the width by taking coordinates in a
basis. Conversely the linear decoding identities over $\mathbb F_p$
extend over every field of characteristic $p$ at the original width.
The first successful width can change in this process.

\begin{theorem}[Prime spectra]\label{th:primes}
The sets $\mathcal P(G)$ of graphs satisfying the one-symbol promise are
precisely the computably enumerable sets of primes. The construction is
effective in an index of the enumerated set. On the graphs produced,
for each prime $p$ either
\begin{enumerate}
\item the cost is $3t+1$ at every width over every finite field of
characteristic $p$, or
\item there is a common cutoff for that characteristic from which
the cost is $3t$ over every such field.
\end{enumerate}
The graph has the interference bounds of Theorem~\ref{geom:compiler}.
\end{theorem}

These alternatives describe the graphs of this construction. For a different
example, the equation $XY-YX=I$ forces $p\mid t$ in characteristic $p$
by taking the trace. On $F[z]/(z^p)$ let $X$ be differentiation and
$Y$ multiplication by $z$. Differentiation descends since $(z^p)'=0$,
and the product rule gives the equation. Direct sums realize every
positive multiple of $p$. Adjoining the shift alternative gives a graph
with prime spectrum equal to all primes, whose attaining widths in
characteristic $p$ are exactly $p,2p,\ldots$. This is the familiar
commutator phenomenon from multilinear representation theory
\cite{KPY,CharMatroids}. A common width across infinitely many
characteristics is a real extra condition.

\subsection{Reading the characteristic without naming it}

Allow an instruction which branches according as counter one is
divisible by the characteristic or not. It leaves that counter unchanged.
A program starting from zero can increment this counter once, then
repeat the increment until the new test first succeeds. It now has
input $p$ in unary. A fixed finite number of ordinary counters suffices
to simulate a recognizer on this input, and all counters can be cleared
on acceptance. Rejection is replaced by an infinite loop. The finite
instruction list is independent of $p$.

Here are the changes to the algebraic construction. An unintended
choice of branch in a nonstandard matrix solution would invalidate the
assertion, so we give the run invariant explicitly.
Use complementary idempotents for spaces $L,R$, a map $D$ on $L$,
maps $Q_q:R\to L$ and maps $a_i,Z_i$ on $R$ for $1\le i\le k$.
Prescribe the corners of operators by sandwiching with the idempotents.
Require different tracks to commute. Put
\[
 U(x)=\prod_{i=1}^k a_i^{x_i}Z_i,\qquad
 W(q,x)=Q_q U(x),\qquad W_*=W(q_{\rm start},0).
\]
Impose $DW_*=0$ and $W_*\ne0$, using the nonzero test
of Lemma~\ref{ex:nonzero}. No square-grid lower bound is needed here.
For an increment impose $Q_q=DQ_{q'}a_i$. For an ordinary branch
use the two equations
\[
 Q_qZ_i=DQ_{q_0}Z_i,\qquad Q_q a_i=DQ_{q_+}.
\]
The zero branch goes to $q_0$ and the other branch subtracts one and
goes to $q_+$. There is no instruction at the accepting state.

Add three operators $H,E,Y$ on the first track, commuting with all other
tracks. In the next displays the unit is the identity of $R$. Require
\begin{equation}\label{eq:residue}
 HZ_1=0,\qquad Ha_1=a_1(H+I),\qquad EH=0,\qquad I-E=YH .
\end{equation}
For the new instruction, with targets $u$ for a multiple of $p$ and
$v$ otherwise, require
\begin{equation}\label{eq:branch}
 Q_q=DQ_uE + DQ_v(I-E).
\end{equation}
These are finite equations with integer coefficients. No field-dependent
exponent occurs in the system.

\begin{lemma}\label{lem:residue}
On every counter configuration in characteristic $p$,
\[
 HU(x)=x_1U(x),\qquad
 EU(x)=
 \begin{cases}
 U(x)& p\mid x_1,\\
 0& p\nmid x_1.
 \end{cases}
\]
Consequently every step $(q,x)\longrightarrow(q',x')$ forces
$W(q,x)=D W(q',x')$ in every solution.
\end{lemma}
\begin{proof}
Move $H$ past $a_1$ successively and then use $HZ_1=0$.
For a nonzero scalar $x_1$ in the field, $EHU(x)=0$ forces $EU(x)=0$.
For scalar zero, $(I-E)U(x)=YHU(x)=0$. Multiplication of
\eqref{eq:branch} on the right by $U(x)$ now selects the required
branch. For an ordinary branch move its track to the front of the
product. Its first factor is $Z_i$ or $a_i$ as appropriate. The two
ordinary equations and the increment equation give the claimed identity.
No diagonalization of an arbitrary $H$ is used.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:primes}]
The upper bound follows by enumerating pairs $(p,t)$ and trying the
finitely many encoder matrices. For the converse use the program just
described for the given set. Let $W_j$ denote the configuration map
after $j$ steps. If the run continues through step $n$, then
\[
 D^jW_j=W_*\ne0,\qquad D^{j+1}W_j=0
 \quad (0\le j\le n).
\]
Apply these maps to one vector on which $W_*$ is nonzero. The resulting
$n+1$ vectors are independent by applying the highest relevant power of
$D$ to any proposed dependence. An infinite run therefore rules out
every finite-dimensional solution.

Conversely suppose the program accepts at step $T$ in characteristic $p$.
Take $L$ with basis $e_0,\ldots,e_T$ and $De_i=e_{i-1}$ with
$De_0=0$. Give $R$ basis $f_x$ on the grid $\{0,\ldots,T\}^k$.
Use forward shifts for $a_i$, zero at the far face, and zero-coordinate
projections for $Z_i$. For $H,E,Y$ use diagonal entries
\[
 x_1,\qquad \mathbf1_{p\mid x_1},\qquad
 \begin{cases}0&p\mid x_1,\\ x_1^{-1}&p\nmid x_1,\end{cases}
\]
in the prime subfield. These satisfy \eqref{eq:residue}, including
at the far face where both sides of the shift equation vanish.
Set $Q_q f_x=e_{T-r}$ if the unrestricted deterministic run from
$(q,x)$ reaches the accepting state with all counters zero after
$r\le T$ steps. Set it to zero in every other case.

A successor requiring $r<T$ steps contributes $D e_{T-r}=e_{T-r-1}$.
One requiring $T$ steps contributes zero, as does one with no qualifying
run. At a clipped increment from coordinate $T$ the successor would
need at least $T+1$ decrements to clear that coordinate. At the far face
of $Q_q a_i=DQ_{q_+}$ the right side vanishes because clearing coordinate
$T$ takes at least $T$ steps. The initial map sends the origin to $e_0$
and all other basis vectors to zero.

The same assignment exists over every field of characteristic $p$.
Enlarge $L$ by arbitrary unused coordinates, extending its operators
by zero and keeping the unit on the enlarged space. Impose the nonzero
test afresh in the full matrix ring at the new width. Thus every width
at least $T+1+(T+1)^k$ works. Apply Proposition~\ref{ex:wrap} to obtain
the one-symbol bound in all cases.
\end{proof}

\subsection{The order of the quantifiers}\label{sec:quantifiers}

For a graph under the lower bound define three predicates
\begin{align*}
 \mathsf{Some}(G)&:\quad \exists F\ \exists t\quad b_F(G,t)=3t,\\
 \mathsf{Common}(G)&:\quad \exists t\ \forall F\quad b_F(G,t)=3t,\\
 \mathsf{Each}(G)&:\quad \forall F\ \exists t\quad b_F(G,t)=3t .
\end{align*}
Fields here are finite, and widths are positive. A uniform finite bound
on the first width has the same meaning as $\mathsf{Common}$. Take a
common multiple of all widths up to the bound and concatenate codes.
The encoders at the common width can depend on $F$.

\begin{theorem}\label{th:quantifiers}
The first two predicates are $\Sigma^0_1$-complete, and the last is
$\Pi^0_2$-complete under computable many-one reductions.
These lower bounds already hold on the one-symbol instances.
\end{theorem}
\begin{proof}
For $\mathsf{Some}$ enumerate fields and blocks. For $\mathsf{Common}$
at a fixed $t$, quantify an encoder and linear decoders with prescribed
identity and zero blocks. This gives a first-order sentence in the
language of fields. Test it over all finite fields by Ax's theorem
\cite{Ax}. Then enumerate $t$. Hardness for both predicates follows
from the field-independent halting construction.

For $\mathsf{Each}$ the outer quantifier ranges over an effective list
of finite fields, and a code at a given width is a finite check.
Given a program on the nonnegative integers enumerate the $j$th prime
(starting at $j=0$) whenever the program halts on $j$. Dovetail all
these simulations. By Theorem~\ref{th:primes} the resulting graph
satisfies $\mathsf{Each}$ exactly when the program is total.
For an arbitrary decidable predicate $P(e,j,s)$ use the program on $j$
searching for $s$ with $P(e,j,s)$ true. This gives the lower bound.
\end{proof}

\begin{corollary}
There is a single finite graph with limiting linear cost three over
every finite field for which no algorithm, given a prime $p$, can
decide attainment over $\mathbb F_p$. On that graph there is no
computable function of $p$ bounding the first successful width on all
primes for which one exists.
\end{corollary}
\begin{proof}
Use a computably enumerable nonrecursive prime spectrum. A computable
bound would make finite search decisive on every input prime.
\end{proof}

\subsection{A finite obstruction in characteristic zero}\label{sec:zerochar}

The obstruction to a common width has a useful algebraic description.
For a field $K$, possibly infinite, use the same matrix definition
of a length-$3t$ encoder. We ask only for linear decoding identities.
For each $t$ let $\mathcal P_t$ consist of primes at which those
identities have a solution over \emph{some extension} of the prime field.
The extension in this definition is essential. A polynomial can have
roots in infinitely many prime fields and fail to have roots in
infinitely many others.

\begin{proposition}\label{prop:common}
At fixed width $\mathcal P_t$ is finite or cofinite, effectively.
It is cofinite exactly when the identities have a solution over a
field of characteristic zero. Moreover the following are equivalent
for a graph with a three-message acyclic set.
\begin{enumerate}
\item There is a common attaining width over all finite fields.
\item Every prime belongs to $\mathcal P(G)$ and some positive width
admits a length-$3t$ linear code in characteristic zero.
\item There is a finite list of widths such that over some finite
extension of each prime field a width on the list works.
\end{enumerate}
\end{proposition}
\begin{proof}
Represent the encoder by $3t$ by $t$ blocks $P_j$ and decoders by $t$
by $3t$ matrices $B_i$. Require
\[
 B_iP_i=I_t,\qquad B_iP_j=0\quad(j\in I_i).
\]
This is a list of integer polynomials $f_\nu$ in ordinary commuting
variables. If there is no characteristic-zero solution, the weak
Nullstellensatz gives a certificate
\[
                  \sum_\nu h_\nu f_\nu = N
\]
with integral polynomials $h_\nu$ and a nonzero integer $N$. Indeed
one can solve the finite linear system for coefficients over
$\mathbb Q$ at any degree where a certificate exists over its
algebraic closure, and clear denominators. Thus only the primes
dividing $N$ can occur.

Otherwise there is a solution over $\overline{\mathbb Q}$. All its
entries lie in a single number field $K=\mathbb Q(\theta)$ with
$\theta$ integral. Express the entries as polynomials in $\theta$
with denominators dividing $M>0$. After clearing denominators each
identity is a polynomial divisible by the monic integral minimal
polynomial of $\theta$. For $p\nmid M$, reduce and use any root of
this monic polynomial in an extension of degree at most
$[K:\mathbb Q]$. This proves cofiniteness and supplies a bound on
the extension degrees outside a finite exceptional set.

These alternatives are effective even without degree estimates for
the Nullstellensatz. Search in parallel for the integral certificate
and for an algebraic solution by enumerating monic irreducible
polynomials over the integers and rational coefficient lists in the
resulting fields. At each of the finitely many exceptional primes,
enumerate finite extensions and solutions in parallel with searching
for an ideal membership certificate for $1$ over $\mathbb F_p$.
One of the searches terminates by the same argument. Standard
algebraic tools used here are given in \cite{CLO,Lang}.

The first condition implies the third. For the third, a finite union
of finite sets cannot contain all primes, so at least one width has
a characteristic-zero solution. Restriction of scalars supplies
attainment over every prime field, proving the second condition.
Under the second condition, outside the exceptional set, restriction
of scalars gives a width bounded by $t[K:\mathbb Q]$ for a fixed
characteristic-zero witness width $t$. Include a successful width for
each exceptional prime. Taking a common multiple and extending scalars
proves the first condition.
\end{proof}

Thus the example $XY-YX=I$ is typical in a precise sense. Whenever
every characteristic works but there is no common width, only finitely
many characteristics can work at or below any prescribed width, even
if arbitrary extensions are allowed. In contrast, if there is a single
characteristic-zero witness then only finitely many primes can fail
altogether. This describes why passing from one width to a countable
union of widths in Theorem~\ref{th:primes} changes the problem so much.

\section{Comparing the limiting linear cost with three}
\label{asym:section}

The question in this section concerns the infimum itself. We can arrange
that every finite width costs strictly more than three symbols per input
symbol, on both sides of the reduction. The problem is to distinguish
an excess that vanishes with the width from one that stays positive
uniformly over all fields and widths.

\begin{theorem}[Comparison at three]\label{asym:main}
There is a computable map from words $w$ in a fixed finite alphabet to
directed single-unicast graphs $G_w$, of size $O(1+|w|)$ in vertices and
missing arcs, with the interference bounds of
Theorem~\ref{geom:compiler}. They satisfy
\[
  \operatorname{MAIS}(G_w)=3,\qquad
  3t+1\le b_F(G_w,t)\le 4t
\]
for every finite field $F$ and every $t\ge 1$. Exactly one of the following holds.
\begin{enumerate}
\item For every $\varepsilon>0$ there is $T$ such that
$b_F(G_w,t)\le (3+\varepsilon)t$ for all finite fields $F$ and all $t\ge T$.
\item There is $\eta>0$ such that $b_F(G_w,t)\ge(3+\eta)t$
for all finite fields $F$ and all $t\ge 1$.
\end{enumerate}
No computably enumerable set of graphs contains all the graphs in the
first case and excludes all the graphs in the second.
\end{theorem}

Thus the first case implies $\beta_F(G_w)=3$ simultaneously for every
$F$, and the second gives $\beta_{\rm lin}(G_w)>3$. The order of the
quantifiers in the first case is stronger than separate convergence
over each field. In the second case there is no claim about unrestricted
encoders. We will also give a choice of the family for which the first
case is complete for complements of computably enumerable sets on the
word inputs, with a computable choice of $T$ given the word length and
a positive rational $\varepsilon$.

\subsection{A word test in matrices}

Fix a finite presentation $\Gamma=\langle S\mid R\rangle$ of a group.
We regard $R$ as a list of words representing the identity in the
alphabet $S\cup S^{-1}$, and put
$L=\max(\{1\}\cup\{|r|:r\in R\})$.
Write $\bar u$ for the element of $\Gamma$ represented by a word $u$.
Use two matrix variables $X_s,Y_s$ for each generator. Write $W_u$
for the product obtained by replacing $s$ by $X_s$ and $s^{-1}$ by
$Y_s$, in the written order, with $W_\varnothing=I$.
Impose
\begin{equation}\label{asym:pres}
 X_sY_s=Y_sX_s=I\quad(s\in S),\qquad W_r=I\quad(r\in R).
\end{equation}
For $p=1$ or $2$ add the test
\begin{equation}\label{asym:word}
 \sum_{j=1}^p U_j(W_w-I)V_j=I.
\end{equation}
For $p=1$ set $U_1=I$. All other factors $U_j,V_j$ in this test
are fresh variables.

Finally impose the equations of Lemma~\ref{ex:shift} on a disjoint
list of variables, with the same identity $I$. This is a conjunction
of systems, so each must hold on the whole space. Call the resulting
circuit $C(w,p)$ and its graph $G(w,p)$. The circuit size is
$O(1+|w|)$ for fixed presentation. The shift equations make exact
attainment impossible at every width and cost at most one in maximum
residual rank. In particular Theorem~\ref{geom:compiler} gives the size
and finite-width bounds of Theorem~\ref{asym:main} for either choice
of $p$.

For a word trivial in $\Gamma$ there is a finite certificate that
bounds the excess from below. A certificate of area $a$ is an equality
in the free group on $S$,
\begin{equation}\label{asym:area}
 w=\prod_{j=1}^a h_j r_j^{e_j} h_j^{-1},
 \qquad r_j\in R,\quad e_j\in\{-1,1\}.
\end{equation}
Existence is precisely membership in the normal closure of $R$.
The product may be empty. Certificates can be checked by free
reduction, and enumerating them enumerates the trivial words.

\begin{lemma}[A finite lower bound]\label{asym:gap}
Given \eqref{asym:area}, put
\[
 D=1+p\big(2|w|+a(1+2L)\big).
\]
For $C=C(w,p)$ and every field and width,
\[
 d_C(F,t)\ge t/D,\qquad
 b_F(G(w,p),t)\ge 3t+\left\lceil\frac{t}{K_C D}\right\rceil,
\]
where $K_C$ is the constant of Theorem~\ref{geom:compiler}.
In particular no length of a conjugating word $h_j$ occurs in $D$.
\end{lemma}

\begin{proof}
Suppose the maximum residual rank of an assignment is $d$.
Since $X_sY_s$ differs from $I$ in rank at most $d$, $X_s$ has rank
at least $t-d$. Extend its restriction to a complement of its kernel
to an invertible map $A_s$. Then
\[
 \operatorname{rank}(X_s-A_s)\le d,\qquad
 \operatorname{rank}(Y_s-A_s^{-1})
 =\operatorname{rank}(A_sY_s-I)\le 2d.
\]
The $A_s$ define a homomorphism $A$ on the free group. Replacing one
letter matrix at a time changes a product by rank at most $2d$ per
letter, since multiplication on either side cannot increase rank.
Consequently
\[
 \operatorname{rank}(W_u-A(u))\le 2|u|d,\qquad
 \operatorname{rank}(A(r)-I)\le(1+2L)d\quad(r\in R).
\]
For invertible matrices, the rank of the difference from $I$ is
invariant under inversion and conjugation. It is subadditive under
products by $AB-I=A(B-I)+(A-I)$. Apply this to \eqref{asym:area} in
the repaired representation to obtain
\[
 \operatorname{rank}(W_w-I)\le\big(2|w|+a(1+2L)\big)d.
\]
Equation~\eqref{asym:word} with residual rank at most $d$ gives
$t\le d+p\operatorname{rank}(W_w-I)$. This proves $t\le Dd$.
Minimizing and applying Theorem~\ref{geom:compiler}, using integrality
of the broadcast length, proves both bounds.
\end{proof}

\subsection{Permutation models and the number of summands in the test}

For permutations $\sigma,\tau$ of $t$ points write $d_H(\sigma,\tau)$
for the fraction of points on which they differ. This metric is
invariant under multiplication on either side. We use the finite-set
definition of soficity \cite[Definition~2.10]{KY}. Given a finite
$E\subseteq\Gamma$ containing $1$ and $\delta>0$, a sofic group admits
a map $\theta$ from $E$ to permutations of some common finite nonempty
set such that
\begin{align*}
 d_H(\theta(1),\mathrm{id})&<\delta,\\
 d_H(\theta(g)\theta(h),\theta(gh))&<\delta
                         &&(g,h,gh\in E),\\
 d_H(\theta(g),\theta(h))&\ge 1-\delta
                         &&(g,h\in E,\ g\ne h).
\end{align*}
These are existence conditions. No algorithm to form $E$ as a list
of distinct group elements is assumed.

\begin{lemma}\label{asym:perm}
Let $\Gamma$ be sofic and let $\mathcal U$ be a finite list of words.
For any $\rho>0$ there are permutations $\sigma_s$ on a common set of
$t$ points such that, upon evaluating inverse letters by actual
inverses,
\begin{enumerate}
\item $\sigma_u$ moves at most $\rho t$ points if $u\in\mathcal U$
and $\bar u=1$,
\item $\sigma_u$ fixes at most $\rho t$ points if $u\in\mathcal U$
and $\bar u\ne 1$.
\end{enumerate}
The size $t$ can be taken arbitrarily large.
\end{lemma}

\begin{proof}
Use $E$ consisting of $1$, the generators and their inverses, and the
elements represented by all prefixes of all the listed words. Take
$\sigma_s=\theta(\bar s)$. Then
$d_H(\sigma_s^{-1},\theta(\bar s^{-1}))<2\delta$ by the relation
$s s^{-1}=1$. Starting from the empty prefix and appending one letter
at a time gives
\[
 d_H(\sigma_u,\theta(\bar u))\le (1+3|u|)\delta.
\]
The two conclusions follow by the triangle inequality, taking
$(3+3|u|)\delta<\rho$ for all listed words. Repeating the permutations
on disjoint copies of the set preserves all fractions.
\end{proof}

For a permutation $\sigma$, let $P_\sigma e_i=e_{\sigma(i)}$ and
write $c(\sigma)$ and $f(\sigma)$ for the numbers of cycles and fixed
points. Over every field,
\begin{equation}\label{asym:cycles}
 \operatorname{rank}(P_\sigma-I)=t-c(\sigma),\qquad
 \frac{t-f(\sigma)}{2}\le t-c(\sigma)\le t-f(\sigma).
\end{equation}
The kernel consists of vectors constant on each cycle. The inequalities
follow because a nontrivial cycle uses at least two points. In
particular the formula works even in characteristics dividing cycle
lengths.

If $M$ has rank $r$, the minimum rank of the residual in
\eqref{asym:word} with $W_w-I=M$ is
\begin{equation}\label{asym:truncated}
 \max(0,t-pr).
\end{equation}
The lower bound follows from rank subadditivity. For $p=1$ choose a
projection onto the image of $M$ and compose it on the left with a
section of $M$ on its image to obtain $V_1$. Then $MV_1$ is the
projection. For $p=2$ reduce $M$ by row and column operations to a
diagonal projection of rank $r$. Each $U_j M V_j$ can realize any
coordinate projection of rank at most $r$ by retaining and relocating
pivots. Use disjoint coordinate sets of total size $\min(t,2r)$.
This is the residual version of the rank test in Lemma~\ref{ex:factor}.

\begin{proposition}\label{asym:upper}
Suppose $\Gamma$ is sofic. If $\bar w\ne 1$, then $G(w,2)$ satisfies
the first case of Theorem~\ref{asym:main}. If $\bar w$ has infinite
order, the conclusion holds also for $G(w,1)$.
\end{proposition}

\begin{proof}
Take the matrices of the permutations in Lemma~\ref{asym:perm} and
their inverses. Include the relators in $\mathcal U$, so every residual
in \eqref{asym:pres} has rank at most $\rho t$. For the two-summand test,
also include $w$. By \eqref{asym:cycles} and \eqref{asym:truncated}
its residual rank can be made at most $f(\sigma_w)\le\rho t$.

For one summand include $w,w^2,\ldots,w^m$, all nontrivial. Every
point on a cycle of length at most $m$ is fixed by one of these powers.
The other cycles have length at least $m+1$. Hence the residual rank
for one summand can be taken to be
\[
 c(\sigma_w)\le m\rho t+\frac{t}{m+1}.
\]
This explains why the one-summand argument uses infinite order.
For instance, a fixed-point-free involution has $t/2$ cycles.

Given $\varepsilon>0$, take $m$ large, then $\rho$ small, then a
width $t_0$ large enough that the indicated residuals, including the
shift residual of rank one, are at most $\varepsilon t_0/2$.
The permutations and $t_0$ are common to all fields. The additional
matrices may depend on the field. By Theorem~\ref{geom:compiler} we
have a code of length at most $(3+\varepsilon/2)t_0$. For
$t=k t_0+r$, $0\le r<t_0$, concatenate $k$ copies and use the
$4r$ upper bound on the remainder if $r>0$. The excess over $3t$
is at most $\varepsilon t/2+t_0$, as required for $t\ge 2t_0/\varepsilon$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{asym:main}]
By K\"uhne and Yashfe \cite[Theorem~2.11]{KY} there is a finitely
presented torsion-free sofic group with undecidable word problem.
Fix such a presentation and put $G_w=G(w,1)$. The cited existence
theorem is the only group-theoretic input needed here. We have proved
the permutation-to-matrix step directly, since the formulation in
\cite[Lemma~2.13]{KY} assumes characteristic zero.

Nontrivial words give the first case by Proposition~\ref{asym:upper},
and trivial words give the second by Lemma~\ref{asym:gap}.
The preimage of a computably enumerable separator under the graph map
would enumerate the nontrivial words. The trivial words are already
enumerable by \eqref{asym:area}. Running the two enumerations in
parallel until the input appears would decide the word problem.
\end{proof}

\begin{corollary}\label{asym:nogap}
For any fixed finite field, and also for the infimum over finite
fields, the predicate that the limiting linear cost is at most three
is not computably enumerable, even under the promises of
Theorem~\ref{asym:main}. There is no computable positive rational
function of the graph size that lower bounds the positive excess in
the second case, even for one fixed field.
\end{corollary}

\begin{proof}
Either predicate would separate the cases. If a lower bound $h(n)>0$
existed for some field, enumerate widths over that field and test
whether there is a code with length less than
$(3+h(n))t$. This finite test at each width uses enumeration of the
encoder matrices and the column criterion of Lemma~\ref{geom:decoding}.
The resulting search would also separate the cases. A lower bound for
the excess of the infimum over fields would work for a fixed field.
\end{proof}

The conclusion about gaps concerns a uniform bound from the size.
In contrast, any particular identity certificate gives the explicit
bound of Lemma~\ref{asym:gap}. The argument does not establish
undecidability for a prescribed constant gap, nor does comparison at
a closed threshold by itself imply that the value is uncomputable as
a real number.

\subsection{A decidable family with complete comparison problem}

We now strengthen the reduction using the two-summand test. A set
is co-c.e.\ if its complement is computably enumerable. It is
co-c.e.-complete if in addition every co-c.e.\ set is its preimage
under a total computable map. We encode finite graphs by finite strings.

\begin{theorem}\label{asym:complete}
There is a decidable family $\mathcal D$ of graphs satisfying the
promises and dichotomy of Theorem~\ref{asym:main} for which the set
\[
 \{G\in\mathcal D:\beta_{\rm lin}(G)=3\}
\]
is co-c.e.-complete. It is unchanged if $\beta_{\rm lin}$ is replaced
by $\beta_F$ for any one finite field. Moreover there is a total
computable $T(n,\varepsilon)$, for $n\ge 1$ and rational
$\varepsilon>0$, such that on this set
\[
 b_F(G,t)\le(3+\varepsilon)t\qquad
 \text{for every }F\text{ and every }t\ge T(|V(G)|,\varepsilon).
\]
\end{theorem}

There are two ingredients. We need a single presentation whose word
problem encodes arbitrary halting computations. We also need a
quantitative supply of finite approximate actions for that presentation.
The second ingredient will use only a bound on the derived length.
This avoids needing to solve the word problem in order to obtain a
width bound.

\begin{lemma}\label{asym:machine}
There is a fixed finite presentation of a solvable group of derived
length at most three whose set of trivial words is complete for
computably enumerable sets under computable many-one reductions.
\end{lemma}

\begin{proof}
We spell out the consequence of the machine simulation of
Kharlampovich, Myasnikov and Sapir \cite{KMS} that is needed here.
Let $H$ be the set of encoded pairs of programs and inputs on which
the program halts. This is computably enumerable by simulation, and
every computably enumerable set reduces to it by taking the program
that waits for its input to appear in an enumeration.

By \cite[Theorem~2.6(a) in the preprint, Theorem~2.7(a) in print]{KMS}
there is a deterministic two-counter
Minsky machine with a computable initial configuration $c_m$ on
input $m$ (the second counter is zero), which reaches the stop
configuration with both counters zero for $m\in H$ and runs forever
otherwise. We can avoid using the distinguished stop letter in the
simulation as follows. Redirect entry into the stop state to a new
state $h$, followed by an increment of the first counter leading to a second fresh state and a decrement returning to $h$. Thus the target $c_*=(h,0,0)$ lies on a
two-step cycle. A stop instruction, if written separately, can
equivalently be replaced by an increment followed by a decrement
leading to $h$. The old stop state is unused. The initial configuration
reaches $c_*$ exactly for $m\in H$.

Here are details of the passage to equality. In the semigroup of
\cite[Section~3.1]{KMS} a configuration $(i,u,v)$ has full word
\[
 q_i a_1^u a_2^v A_1 A_2 .
\]
Letters of different counters commute. Starting at a full word in
a used state, the command relations, in either direction, act exactly
as forward or backward machine moves, up to these commutations.
Indeed a decrement requires the corresponding $a_j$ next to the
state letter, and a zero test requires $A_j$ there. The latter is
possible exactly when no $a_j$ precedes $A_j$, since the order
within each counter is preserved. Increments insert the required
letters. These checks work also in reverse. Each move preserves the
full configuration format, and no zero relation for a forbidden
adjacent pair or for the unused stop state can be the first relation
to leave this format. Hence equality of these two full words means
connectivity by machine moves with direction ignored. In a deterministic
transition graph the forward orbits of adjacent configurations meet.
Having intersecting forward orbits is transitive, since two meeting
points on the intermediate orbit are ordered along it. Thus a
configuration connected to $c_*$ reaches its cycle and hence $c_*$
itself.

Apply \cite[Section~4.1, Theorem~4.3(a),(b)]{KMS} to this fixed
machine. The construction there gives a finite presentation (relations
G1 through G8) in a product of three abelian varieties of groups,
so the derived length is at most three. Part (b) translates equality
of the indicated full words into equality of computable group words.
Specifically it uses the letter $x_{q_i A_0}$, followed in the
operation $\ast$ of G8 by $u$ copies of $a_1$, $v$ copies of $a_2$,
then $A_1,A_2$, associated to the left. Each operation is a fixed
group word in its arguments. We use both marker exponents equal to
one on both sides and the last counter zero on both sides. The prime
in the group presentation can be fixed once and is independent of
the coding field. Taking the first resulting word times the inverse
of the second gives a computable $w_m$ with
$\bar w_m=1$ exactly for $m\in H$. The reverse enumerability statement
follows from \eqref{asym:area}. No residual finiteness assertion for
this machine is used.
\end{proof}

\begin{lemma}[A uniform finite-set bound]\label{asym:folner}
For nonnegative $d$ and positive integers $s,k$ there is a computable
integer $B(d,s,k)$ with the following property. In any group $\Lambda$
of derived length at most $d$, for a list $g_1,\ldots,g_s$ of elements,
there is a nonempty finite set $A$ with
\[
 |A|\le B(d,s,k),\qquad
 |g_i A\mathbin{\triangle} A|\le |A|/k\quad(1\le i\le s).
\]
\end{lemma}

\begin{proof}
Take $B(0,s,k)=1$, since the group is then trivial. For $d\ge 1$ take
\[
 m=4sk,\qquad B(d,s,k)=m^s B(d-1,sm^s,2sk).
\]
Let $N=[\Lambda,\Lambda]$ and $Q=\Lambda/N$, with quotient map $\pi$.
The group $Q$ is abelian and $N$ has derived length at most $d-1$.
Push the uniform probability on $\{0,\ldots,m-1\}^s$ to $Q$ by
\[
 (e_1,\ldots,e_s)\longmapsto\prod_i \pi(g_i)^{e_i},
\]
and call this probability $\mu$. Write $g\mu$ for translation on the
left by $\pi(g)$. Then
$\|g_i\mu-\mu\|_1\le 2/m$, since shifting the box along a coordinate
changes only two boundary faces and pushforward contracts the
$\ell^1$ distance. This argument allows arbitrary collisions in $Q$.

Choose representatives $r(q)$ for the support of $\mu$ and its
translates by the $\pi(g_i)$. For $q$ in the support the elements
\[
 n_{i,q}=r(\pi(g_i)q)^{-1}g_i r(q)
\]
belong to $N$. There are at most $sm^s$ of them. Apply induction to
this list, padded with identities if needed, to obtain $A_0\subset N$
with parameter $2sk$. Let $\nu$ be uniform probability on $A_0$.
The probability on $\Lambda$ given by
\[
 \lambda=\sum_q \mu(q)\,r(q)\nu
\]
uses at most $m^s|A_0|$ points. Translating by $g_i$ replaces each
term's representative by $r(\pi(g_i)q)$ and $\nu$ by $n_{i,q}\nu$.
Replacing these latter measures back by $\nu$ costs at most $1/(2sk)$
in $\ell^1$, by induction. The remaining change is at most $2/m$
from the base measure. Therefore
$\sum_i\|g_i\lambda-\lambda\|_1\le 1/k$.

For $u\ge 0$ let $A_u=\{x:\lambda(x)>u\}$. Integrating the lengths of
the intervals below the point masses gives
\[
 \int_0^\infty |A_u|\,du=1,\qquad
 \int_0^\infty\sum_i |g_i A_u\mathbin{\triangle} A_u|\,du
   =\sum_i\|g_i\lambda-\lambda\|_1.
\]
Some nonempty level set therefore has total symmetric difference at
most $|A_u|/k$. Every individual difference satisfies the same bound.
The support bound proves the recurrence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{asym:complete}]
Use the presentation in Lemma~\ref{asym:machine}, with $s=|S|\ge 1$,
and the graph $G(w,2)$. We first give the promised width estimate for
$|w|\le n$ when $\bar w\ne 1$. Put
\[
 k=\max\{1,\lceil 2\max(L,n)/\varepsilon\rceil\},\qquad
 B=B(3,s,k).
\]
Take $A$ from Lemma~\ref{asym:folner} for the generators. For each $s'$
in $S$, left multiplication by $\bar s'$ on $A$, where its image stays
in $A$, is a partial bijection. Extend it arbitrarily to a permutation
of $A$. The inverse permutation extends the corresponding partial
bijection for $\bar s'^{-1}$. For either sign, the exceptional set at
one letter has size at most $|A|/k$.

On evaluating a word $u$, at most $|u||A|/k$ starting points encounter
an exceptional step, by pulling each exceptional set back through
the preceding permutations in order of application. Elsewhere the
word acts by genuine left multiplication by $\bar u$. Thus each
relator moves at most $L|A|/k$ points, and $w$ fixes at most
$n|A|/k$ points. By \eqref{asym:cycles} and \eqref{asym:truncated}
all the group equations including the two-summand test have residual
rank at most $\varepsilon |A|/2$.

Repeat the permutations on $J=\max\{1,\lceil 2/\varepsilon\rceil\}$
copies of $A$, and impose the shift construction once on the full
space of dimension $t_0=J|A|$. Its rank cost of one is then at most
$\varepsilon t_0/2$. The concatenation argument of
Proposition~\ref{asym:upper} gives the computable bound
\[
 T(n,\varepsilon)=\max\{1,\lceil 2JB/\varepsilon\rceil\}.
\]
Only the size bound for $A$ was needed. In particular no algorithm to
identify equal group elements in the construction of $A$ has entered
the proof.

Add $|w|$ vertices to $G(w,2)$ with both side-information arcs
between each new vertex and every other vertex. This preserves
$\operatorname{MAIS}=3$, as an acyclic set containing a new vertex
has size at most one. It also preserves all linear lengths. Restriction
gives one inequality, and for the other each new message may use the
same full-rank block as an old message, since every receiver concerned
can subtract the other terms. No interference count increases. Call the
result $\widehat G_w$ and let $\mathcal D$ consist of these graphs up
to isomorphism. Membership for a graph on $n$ vertices can be checked
by constructing the graphs for the finitely many words of length at
most $n$ and testing isomorphism by permutations. This also justifies
using $n$ in the width estimate.

For trivial words Lemma~\ref{asym:gap} applies. Thus within $\mathcal D$
the second case is enumerable by enumerating trivial words, constructing
their graphs and including all relabelings. Outside $\mathcal D$
membership in the complement is decidable. Finally the map
$m\mapsto\widehat G_{w_m}$ reduces the complement of $H$ to the first
case. This proves completeness and all claimed uniformities.
\end{proof}

\section{The boundary at two}
\label{asym:boundary}

The decision criterion at two is classical. Blasiak, Kleinberg and
Lubetzky \cite[Theorem~3.9]{BKL} give the compatible-function
criterion and a polynomial-time algorithm. Maleki, Cadambe and Jafar
\cite[Corollary~1 and Theorem~4]{MCJ} formulate the criterion in terms
of alignment sets and give the vector-linear construction. We give
the single-unicast proof, keeping track of the field, width and error.
This also leads to a sharp bound on the first attaining width as a
function of the number of messages.

Form the undirected \emph{alignment graph} on the messages by making
each interference set $I_i$ a clique. A conflict is a pair $i,j$
with $j\in I_i$. It is internal if $i,j$ belong to the same connected
component of the alignment graph. Write $\Delta$ for the minimum
alignment-graph distance of an internal conflict and put
$\Delta=\infty$ if there is none. For $\Delta=\infty$ define a
simple graph $Q$ on the components by joining components containing
the ends of a conflict. We use $\chi(Q)$ for its chromatic number,
with the empty graph assigned zero colors.

\begin{theorem}[The half-rate criterion]\label{asym:two}
The following conditions are equivalent.
\begin{enumerate}
\item $\Delta=\infty$.
\item $\beta(G)\le 2$.
\item $\beta_{\rm lin}(G)\le 2$.
\item For every finite field $F$, $b_F(G,t)\le 2t$ at all sufficiently
large widths.
\end{enumerate}
More precisely, if $\Delta<\infty$ then
\[
 \beta(G)\ge 2+\frac{1}{\Delta},\qquad
 b_F(G,t)\ge 2t+\left\lceil\frac{t}{\Delta}\right\rceil.
\]
If $\Delta=\infty$ and $|F|=q$, then $q^t+1\ge\chi(Q)$ suffices for
$b_F(G,t)\le 2t$.
\end{theorem}

\begin{proof}
First suppose $\Delta=\infty$. Color $Q$ properly. Assign each
color a different line in the plane over the degree-$t$ extension of
$F$. To recall why this extension exists, in a splitting field of
$Z^{q^t}-Z$ the roots are distinct by the derivative, and form a
field by the Frobenius identity and closure under inversion. They
include $F$ and number $q^t$, hence the dimension is $t$. The lines
have representatives $(1,a)$ and $(0,1)$, giving $q^t+1$ choices.
On restriction of scalars each line becomes a $t$-space in $F^{2t}$
and distinct lines meet trivially. Every message uses the space of
its color. At a receiver with interference, all interferers lie in
one component and have a color different from the receiver's color.
The column criterion gives the code.

Now let $\Delta<\infty$. For a linear broadcast of length $b$ write
$P_i$ for its column spaces. Each interference sum has dimension
at most $b-t$. Therefore consecutive spaces on any alignment path
satisfy
\[
 \delta(P_j,P_k)=\dim(P_j+P_k)-t\le b-2t.
\]
At the ends of a path witnessing $\Delta$ the spaces meet trivially,
so their distance is $t$. The triangle inequality gives
$t\le\Delta(b-2t)$, including the claimed rounding.

For completeness the same path gives a converse for unrestricted
broadcasts. Let the independent uniform messages $X_i$ have common
entropy $h$ bits, the broadcast be $Y$ with alphabet of size at most
$2^b$, and the largest decoding error probability be $\alpha$. We
can take decoders deterministic by minimizing error given the
observations. Write $X_D=(X_j)_{j\in D}$ and set
\[
 f(D)=H(Y\mid X_{D^c}),\qquad h'=h-1-\alpha h .
\]
This function is nonnegative, increasing, bounded by $b$ and
submodular. Indeed $H(Y,X_{D^c})$ is submodular by nonnegativity
of conditional mutual information and complementation of sets, and
the subtracted term $H(X_{D^c})$ is modular by independence. For
$U\subseteq I_i$, conditioning on $X_{(U\cup\{i\})^c}$ supplies all
the side information of receiver $i$. Its conditional uncertainty
about $X_i$ after seeing $Y$ is at most $1+\alpha h$, by describing
the error indicator and on error the message. Therefore
\[
 f(U\cup\{i\})-f(U)\ge h'.
\]
In particular a singleton has value at least $h'$, a conflicting
pair has value at least $2h'$, and an alignment edge has value at
most $b-h'$ by using its witnessing receiver.

Let $v_0,\ldots,v_\Delta$ be a shortest path witnessing the conflict.
Submodularity applied successively to the path and the next edge
subtracts at least the value of the shared singleton at each step.
Hence
\[
 2h'\le f(\{v_0,\ldots,v_\Delta\})
 \le \Delta(b-h')-(\Delta-1)h'.
\]
Dividing by $\Delta h$ and letting $h$ tend to infinity and
$\alpha$ to zero yields the asserted lower bound. For zero error
one may take $h'=h$ throughout. Together with
$\beta(G)\le\beta_{\rm lin}(G)\le\beta_F(G)$ this proves the
equivalences.
\end{proof}

\subsection{How large can the first feasible width be?}

For a fixed field and width one can describe the additional restriction
exactly. Let $\mathcal K(q,t)$ be the graph of $t$-dimensional
subspaces of $\mathbb F_q^{2t}$, with adjacency meaning trivial
intersection. For $\Delta=\infty$,
\begin{equation}\label{asym:hom}
 b_{\mathbb F_q}(G,t)\le 2t
 \quad\Longleftrightarrow\quad
 \text{there is a graph homomorphism }Q\longrightarrow\mathcal K(q,t).
\end{equation}
Indeed, pad a short broadcast to length $2t$. Each nonempty
interference sum has dimension exactly $t$, so all its members have
the same space. This forces equality throughout each alignment
component, while every conflict forces trivial intersection.
Conversely any such assignment satisfies the column criterion.
A clique of size $k$ in $Q$ thus requires
\[
 k(q^t-1)\le q^{2t}-1,
\]
by counting nonzero vectors. This recovers the line construction's
threshold $k\le q^t+1$ when $Q$ is complete. For general $Q$,
\eqref{asym:hom} does not require nonadjacent components to use spaces
from a common collection of pairwise disjoint spaces.

\begin{lemma}[A counting bound without linearity]\label{asym:nonlinear}
Let each message take $a\ge 2$ possible values. If an exact broadcast
uses at most $a^2$ outputs, then every clique in $Q$ has size at most
$a+1$.
\end{lemma}

\begin{proof}
The absence of internal conflicts follows from the zero-error path
bound in Theorem~\ref{asym:two}, with $h=\log_2 a$. Fix an input
and its output $y$. Let $B_j$ consist of the outputs obtained by
varying message $j$ alone. Each $B_j$ contains $y$ and has size $a$
by decoding at $j$.

For $j,k\in I_i$, fix the side information of receiver $i$ at the
chosen input. For each of the $a$ possible values of message $i$,
allow all interferers to vary. The resulting output sets are disjoint
by decoding at $i$. Each has at least $a$ elements by varying $j$
alone, so each has exactly $a$. For the chosen value of message $i$
this set contains both $B_j$ and $B_k$, forcing $B_j=B_k$. Thus the
sets are constant on alignment components.

If $j\in I_i$, an output obtained by changing message $i$ to a
different value cannot arise by varying $j$ alone, again by decoding
at $i$. Hence $B_i\cap B_j=\{y\}$. After deleting $y$, the sets
for a clique of size $k$ are disjoint subsets of the remaining
outputs, so $k(a-1)\le a^2-1$.
\end{proof}

\begin{theorem}[Sharp worst-case width at two]\label{asym:width}
For $n\ge 1$ let $k$ be the largest integer with $\binom{k}{2}\le n$.
Among the $n$-message single-unicast instances with $\beta(G)\le 2$,
the largest possible first positive width satisfying
$b_{\mathbb F_q}(G,t)\le 2t$ is
\[
 \min\{t\ge 1:q^t+1\ge k\}.
\]
The same maximum holds if each receiver has at most two interferers
and each message interferes at most twice. Both conclusions also hold
for arbitrary zero-error encoders on $q$-ary words of length $t$
using at most $q^{2t}$ outputs, where $q$ is a prime power.
\end{theorem}

\begin{proof}
Each receiver contributes at most one edge of $Q$, since its
interferers, if present, belong to a single component. In a proper
coloring by the minimum number of colors, every two color classes
have an edge between them, or they could be merged. Thus
\[
 \binom{\chi(Q)}{2}\le |E(Q)|\le n,
\]
and Theorem~\ref{asym:two} gives the upper bound.

If $k\le 3$ the proposed maximum is one, attained for instance with
empty interference. Suppose $k\ge 4$. Orient the edges of the complete
graph on $k$ labels so that the incoming and outgoing degrees differ
by at most one at each label. For odd $k$, order the labels cyclically
and direct each label towards the next $(k-1)/2$ labels. For even
$k$, do this with $k+1$ labels and delete one. Each label has positive
outdegree.

Make a message for each oriented edge, assigned to the label at
its tail. The receiver for an edge ending at label $v$ will have
a nonempty interference set of messages assigned to $v$. To choose
these sets, list the $r$ messages assigned to $v$ as $x_1,\ldots,x_r$.
There are $l$ edges ending at $v$ with $r-1\le l\le r+1$.
Give $r-1$ of the corresponding receivers the pairs
\[
 \{x_1,x_2\},\ \{x_2,x_3\},\ \ldots,\ \{x_{r-1},x_r\}.
\]
For the at most two remaining receivers use the singleton $\{x_1\}$
and then $\{x_r\}$ as needed. When $r=1$ these are the same singleton,
used at most twice. This completes the specification, since every
other message distinct from a receiver's demand is known to it.

Each message interferes at most twice, and each receiver faces at
most two messages. The pairs connect exactly the messages with the
same label. Every conflict goes across labels and each label pair
has a conflict by its oriented edge. Thus $Q$ is the complete graph
on $k$ labels. Lemma~\ref{asym:nonlinear} with $a=q^t$ proves
necessity of the stated width. The construction uses $\binom{k}{2}$
messages. To reach $n$, add vertices with all side-information arcs
in both directions as in the proof of Theorem~\ref{asym:complete}.
\end{proof}

\begin{example}
Over the binary field a first width of two already occurs on six
messages. Take four labels with the directed cycle
$1\to2\to3\to4\to1$ and the additional edges $1\to3$ and $2\to4$.
The construction uses two pairs and four singleton interference sets.
Four mutually disjoint lines would be needed in the binary plane,
which has only three. At width two the plane over the field of four
elements has five lines, and four suffice.
\end{example}

\subsection{Integer thresholds and interference bounds}

\begin{proposition}\label{asym:degrees}
Suppose either that each receiver has at most $d$ interferers or
that each message interferes at most $d$ times. Then
$b_F(G,t)\le (d+1)t$ whenever $|F|^t\ge |V(G)|$. In particular,
on instances with $\operatorname{MAIS}(G)=3$ either bound with
$d=2$ forces equality at three at all sufficiently large widths.
\end{proposition}

\begin{proof}
In the first case, over the degree-$t$ extension assign distinct
elements $a_i$ to the messages. Use the columns
$(1,a_i,\ldots,a_i^d)^{\mathsf T}$. Any $m\le d+1$ of them are
independent by the Vandermonde determinant in the first $m$ rows.
Thus each desired symbol can be recovered, and restriction of scalars
gives the bound.

For the second case reverse the digraph. To justify this operation at
exact width, consider block matrices $M$ with $t$ by $t$ blocks,
$M_{ii}=I$ and $M_{ij}=0$ for $j\in I_i$. Their minimum rank equals
$b_F(G,t)$. Indeed an encoder with blocks $P_j$ admits linear maps
$D_i$ that invert $P_i$ and annihilate all interfering blocks by
Lemma~\ref{geom:decoding}. Taking $M_{ij}=D_iP_j$ produces a matrix of
rank at most the broadcast length. Conversely a rank factorization
of $M$ supplies such maps and blocks with length equal to the rank.
Transposition preserves rank and exchanges the two systems of zero
constraints. Thus $b_F(G,t)=b_F(G^{\rm op},t)$, giving the result.
The last claim follows from the acyclic-set lower bound.
\end{proof}

\begin{corollary}\label{asym:integer}
For comparisons of $\beta_F$ with an integer, for any fixed finite
field, and for comparisons of $\beta_{\rm lin}$, three is the first
nonnegative integer $h$ for which the predicate of being at most $h$
is undecidable. At every fixed integer $h\ge 3$ this predicate is
not computably enumerable on arbitrary directed single-unicast graphs.
\end{corollary}

\begin{proof}
Only the empty graph has cost zero. On a nonempty graph the threshold
one holds exactly when every interference set is empty. Then the sum
of all messages suffices, while any conflict requires two disjoint
$t$-spaces. Threshold two is decided by connected components and the
conflict test of Theorem~\ref{asym:two}, in polynomial time.

For $h=3$ use Corollary~\ref{asym:nogap}. For larger $h$, add $h-3$
isolated vertices in the side-information graph, with no arcs in
either direction. Each new receiver faces every other message.
Thus the new spaces form a direct sum of dimension $(h-3)t$ disjoint
from the span of the old spaces. Indeed any relation violating this
claim would put a nonzero vector of one new space in the sum of all
the others and the old span. Quotienting by the new sum recovers a
valid representation of the original graph. Conversely one may append
the new messages uncoded. This increases every length by exactly
$(h-3)t$, hence shifts both limiting costs by $h-3$. It need not
preserve the interference bounds.
\end{proof}

\section{Exact transfers at a fixed width}\label{sec:transfers}

This section keeps the alphabet, message width and integer budgets
visible. The network and description architectures are the ones in
\cite[Section 4]{AnonIndex} and \cite[Section 10.7]{AnonMulti}.
Dividing by the width and taking a limit before performing these
transfers would erase the distinction in the first reduction.

\subsection{A bottleneck with three links}

Consider a directed acyclic network with one source and one destination
for each vertex. Every source holds a word of width $t$. A link to a
splitter carries that word. The splitter feeds a common encoder and
each destination having that word as side information in the index
problem. The encoder sends a common transcript of length $c$ to a relay.
The relay has a separate length-$c$ bundle to each destination. The
source, side and encoder-input links have capacity $t$. All capacities
count $F$-symbols. A bundle can be split into parallel links with the
same total capacity. All encoding and relay functions are linear.
The destinations may use arbitrary exact decoders.

\begin{center}
\begin{tikzpicture}[>=Stealth,box/.style={draw=deep,fill=fog,rounded corners=2pt,
 minimum height=8mm,inner sep=4pt,font=\small}]
\node[box] (x) at (0,0) {source $j$};
\node[box] (p) at (2.5,0) {splitter};
\node[box] (e) at (5.3,0) {encoder};
\node[box] (r) at (8.2,0) {relay};
\node[box] (y) at (10.9,0) {destination $i$};
\draw[->] (x)--node[above]{$t$}(p);
\draw[->] (p)--node[above]{$t$}(e);
\draw[->,deep,very thick] (e)--node[above]{$c$}(r);
\draw[->] (r)--node[above]{$c$}(y);
\draw[->] (p.south) -- ++(0,-.85) -| (y.south);
\node[below,font=\small] at (6.7,-1.3) {$t$ symbols when $i\to j$ is a side-information arc};
\end{tikzpicture}
\end{center}

The diagram shows one source and destination. The encoder and relay
are shared by all pairs, and every destination has a single relay bundle.

\begin{proposition}\label{app:central}
The minimum feasible $c$ is $b_F(G,t)$. If $G$ satisfies the one-symbol
promise, link length $s$ on every ordinary edge and three parallel
links of length $s$ on each common bundle give maximum symmetric
integer source width
\[
 \begin{cases}
 s& b_F(G,s)=3s,\\
 s-1& b_F(G,s)=3s+1.
 \end{cases}
\]
Here source width zero means the trivial code.
\end{proposition}
\begin{proof}
The transcript on the central cut is a linear map of the sources.
Given it and its known messages, receiver $i$ can simulate the relay,
all its side links and its network decoder. This gives an index code.
Conversely transmit the index code on the central cut and repeat it
to every destination. The splitters forward their source messages.
For the second statement, fixing all other inputs gives an injective
map from a source into its first link. Hence source width at most $s$
is necessary. At width $s$ the first part applies with $c=3s$.
If $s\ge2$, at width $s-1$ the cost is at most $3(s-1)+1\le3s$,
and unused coordinates can be filled with zeros. The case $s=1$
follows directly.
\end{proof}

The asymptotic symmetric rate is always one on these networks.
One more scalar in each common bundle suffices for full rate at every
block length. With exactly three ordinary links per bundle the entire
set of lengths at which full rate is possible is the attaining spectrum.
This gives the same first successful length, including its exact
dependence on the running time in Theorem~\ref{ex:exact}. It is
important here that the relay outputs be able to deliver the transcript.

\begin{corollary}\label{app:degree}
There is also an acyclic network with all local in-degrees and
out-degrees at most two, one source and sink per session, and a
distinguished cut of three edges of capacity $s$, with the same
maximum symmetric integer width. All its edges have capacity $s$.
Adding a single edge of capacity one between two specified nodes
suffices for full rate on every one-symbol instance.
\end{corollary}
\begin{proof}
Split the outgoing copies of each source through a binary tree
after its initial edge. For each of the three central packets use a
separate binary distribution tree after the cut. To realize the
encoder, each output packet is a sum of local linear functions of
the source words. Use a binary addition tree for each packet. Feed
its leaves from the respective source-copy trees. At each destination a
linear decoder exists by Lemma~\ref{geom:decoding}. It is a sum of one
contribution from each known source and one from each common packet,
padding the demand to $s$ when needed. Compute these using separate
leaf maps and a binary addition tree.

Provide a fourth addition tree and distribution tree in the same way,
with a missing connection at the cut. With the connection absent, the
distribution root can send only zero. With capacity one it can distribute
the spare symbol, padded by zeros. Internal edges of these trees have
capacity $s$, so no other edge changes. Every tree has a separate root,
and the cut links connect individual pairs of roots. Vertices of degree
one may be inserted to keep every pair of roles distinct. All these
choices specify the wiring independently of the code. In any solution,
cutting the central edges leaves each sink with information only from
the transcript and its prescribed side messages. This proves the same
converse.
\end{proof}

This yields the following formulation without a budget variable.
Given a network of the indicated form and a missing edge, the graph
with the edge can carry full rate already at length one. The graph
without the edge has limiting symmetric rate one. Asking if removal
preserves full rate at \emph{some} finite length is c.e.-complete.
For the upper bound at a prescribed field enumerate local coefficient
matrices at successive lengths. Hardness follows by applying the
corollary to the graphs of Theorem~\ref{ex:exact}. The distinction
between loss of exact attainment and loss in asymptotic rate is
essential in comparing this question with edge removal and zero-error
problems such as \cite{LE}.

\subsection{Multiple descriptions and local repair costs}

There is one encoder seeing the whole tuple $x\in V=(F^t)^n$.
It sends a common description and one description for each of the $a$
arcs $i\to j$ in the side-information graph. A singleton decoder for
that arc must recover $x_j$ from the arc alone. Decoder $i$ receives
the common description and precisely the descriptions in row $i$,
that is, on its outgoing arcs. Its demand is $x_i$. It receives no
side information. Equal strings on different arcs are charged
separately. Encoders are linear and all decoders are exact.

Write $\pi_i$ for the coordinate projection and
$N_i=\{j:i\to j\}$. Given a candidate common map $A:V\to F^c$, define
\[
 K_i(A)=\ker A\cap\bigcap_{j\in N_i}\ker\pi_j,\qquad
 h_i(A)=\dim\pi_i K_i(A).
\]
This dimension measures the ambiguity left after being told the common
description and the words that the singleton decoders can recover.
It can be computed by subtracting two ranks. Specifically, append the
rows of $\pi_i$ to the matrix stacking $A$ and all $\pi_j$ for
$j\in N_i$. The increase in rank is $h_i(A)$.

\begin{theorem}[Individual budgets]\label{app:row}
For fixed $A$, description budgets $\ell_{ij}$ are feasible if and only if
\begin{equation}\label{eq:budget}
 \ell_{ij}\ge t \quad(i\to j),\qquad
 \sum_{j\in N_i}(\ell_{ij}-t)\ \ge\ h_i(A)\quad(1\le i\le n).
\end{equation}
In particular, if $N_i$ is empty, the common map must by itself
determine $x_i$.
\end{theorem}
\begin{proof}
Let $B_{ij}$ be the linear map sent on an arc. Because its singleton
decoder is exact, $\ker B_{ij}\subseteq\ker\pi_j$. Otherwise two
indistinguishable inputs could differ in the demanded word. By duality
the row space contains all $t$ coordinate rows of $\pi_j$. Extend
those rows to a basis of the row space, using at most $\ell_{ij}-t$
additional rows. The arc and this new description determine each
other by linear operations on their images.

Restrict to $K_i(A)$. On this space the common map and all outgoing
head words vanish. Stack the additional rows from that row of arcs in
a matrix $B$. Exact recovery implies that the kernel of $B$ restricted
to $K_i(A)$ lies in the kernel of $\pi_i$ there. Hence its rank is
at least $h_i(A)$, proving necessity.

Conversely choose $h_i(A)$ linear functions on $F^t$ that together
restrict to an isomorphism on $\pi_i K_i(A)$ onto $F^{h_i(A)}$.
Send these functions of $x_i$ distributed across the available slots
of row $i$, together with the required head word on each arc.
This can be done independently for every $i$. If two tuples yield
the same observations at $i$, their difference belongs to $K_i(A)$
and its $i$th coordinate is killed by all the chosen functions. That
coordinate is zero. This proves exact decoding, including the case
of a row with no slots.
\end{proof}

\begin{corollary}\label{app:sum}
The minimum sum of the lengths of all the descriptions is exactly
\[
                  at+b_F(G,t).
\]
Moreover, allowing all $c\ge0$ and all maps $A$ as above gives
\begin{equation}\label{eq:variational}
 b_F(G,t)=
 \min_{\substack{c,A\\ h_i(A)=0\ \text{if }N_i=\varnothing}}
             \left(c+\sum_i h_i(A)\right).
\end{equation}
\end{corollary}
\begin{proof}
Broadcast a common map together with all the additional functions in
the sufficiency proof. Receivers in the index problem already know
the outgoing head words and can recover their demands. This proves
that every candidate on the right of \eqref{eq:variational} costs at
least $b_F(G,t)$. A shortest index code as $A$ makes every $h_i(A)$
zero, giving equality. For a fixed feasible $A$, Theorem~\ref{app:row}
makes the minimum sum of arc lengths $at+\sum_i h_i(A)$, since surplus
can be placed on any arc of its row. This proves the sum identity.
\end{proof}

Thus the entire deviation from $(a+3)t$ for our first family is one
scalar or zero. This conclusion concerns separately charged integer
lengths, without rate closure or rounding. A stronger demand that the
common description have length exactly $3t$ leads to a useful diagnostic.

\begin{proposition}[Locating the spare symbol]\label{app:localize}
Suppose $b_F(G,t)=3t+1$ and fix $i$ with $N_i\ne\varnothing$.
The following are equivalent.
\begin{enumerate}
\item The common budget is $3t$ and one extra scalar on one outgoing
arc of $i$ suffices, with every other arc of length $t$.
\item Some shortest linear index encoder has in its row space a
nonzero linear functional of $x_i$ alone.
\item Replacing message $i$ by a word of width $t-1$ and keeping the
other widths at $t$ reduces the shortest broadcast length to $3t$.
A width-zero word is constant.
\end{enumerate}
If the allocation works on one outgoing arc of $i$, it works on any outgoing arc of $i$.
\end{proposition}
\begin{proof}
By Theorem~\ref{app:row} only $h_i(A)$ can be positive, and it
must equal one since a length-$3t$ index code is impossible. The
sufficiency proof appends a single nonzero function of $x_i$ to the
common broadcast. This proves the second statement.
Make this function the first coordinate of $x_i$ by a change of basis
and one of the encoder rows by another change of basis. Setting this
coordinate to zero allows that row to be deleted. Conversely one can
supply the deleted coordinate separately, so the shortened optimum
cannot be smaller than $3t$.

Finally take a code for the shortened problem as the common description.
Send the omitted coordinate on any one of the specified arcs in
addition to the head word. All other receivers can use the shortened
code, truncating a known word when necessary. Receiver $i$ has the
missing coordinate. All singleton demands are met.
\end{proof}

\subsection{Linear storage and simultaneous guessing}

There is another exact interpretation of the spare scalar. A storage
subspace is a linear subspace $U\subseteq V$ in which each coordinate
$x_i$ can be recovered from $x_{N_i}$. Write $\alpha_F(G,t)$ for its
largest dimension. Local recovery rules may initially be arbitrary.
For recovery on a subspace, the map from the projection onto $N_i$ to
the $i$th coordinate is linear on its domain. Extend it to the full
side-information space by extending a basis.

\begin{proposition}\label{app:storage}
For every $G,F,t$ with $n$ vertices,
\[
 \alpha_F(G,t)=nt-b_F(G,t).
\]
In the simultaneous guessing game in which each player sees its
side-information words and uses a linear guess, the largest probability
of joint success for independent uniform inputs is $|F|^{-b_F(G,t)}$.
\end{proposition}
\begin{proof}
The kernel of an index encoder is a storage subspace since the broadcast
on that kernel is fixed. Conversely a quotient map with kernel a storage
subspace is an index encoder. Two tuples with the same quotient differ
by a storage word, and agreement on a known row then forces agreement
on the demand. Rank-nullity proves the formula. The simultaneous
fixed points of linear guesses are a storage subspace. Conversely the
extended local recovery rules for a maximal storage subspace succeed
on that whole space. Counting tuples proves the probability assertion.
\end{proof}

This is the finite linear specialization of the duality in
\cite{Storage,TwoSided}. In our first family the dimension is
$(n-3)t$ or $(n-3)t-1$. With $q=|F|$, a player team can guarantee
joint probability $q^{-3t}/q$ and can never exceed $q^{-3t}$. The
question whether the factor $q$ can ever be recovered by linear
strategies is c.e.-complete even at fixed $q$. Taking logarithms and
normalizing by $t$ gives the same limit in both cases.

\subsection{An error criterion for a fixed linear encoder}

The following observation explains why allowing small decoding error
does not smooth out the one-symbol difference for a linear encoder with
uniform inputs. It applies separately at each width.

\begin{lemma}\label{app:error}
Let $X$ be uniform on $V$, and fix the linear broadcast $A$. The best
probability of a correct demand at receiver $i$ is exactly
$q^{-h_i(A)}$. In particular if each receiver has error strictly less
than $1-1/q$, all receivers can decode exactly from this same encoder.
\end{lemma}
\begin{proof}
Each nonempty fiber of $(A,\pi_{N_i})$ is a coset of $K_i(A)$.
The conditional law of $X_i$ is uniform on a translate of
$\pi_i K_i(A)$, since all fibers of a linear map onto its image have
the same size. Any choice from that translate attains the stated
probability. Strict inequality at the threshold forces $h_i(A)=0$.
\end{proof}

Thus even arbitrary randomized decoding of a fixed linear broadcast
cannot turn a failed block into a successful one at small error.
For joint error the same strict sufficient condition follows by
marginalization. This argument requires uniform inputs and linear
encoding. In particular we do not use it to draw a converse for
general nonlinear asymptotic comparison.

\section{Consequences and remaining distinctions}\label{sec:outlook}

\subsection{Two limiting observations with different logical costs}

For the length function of Theorem~\ref{ex:exact} a prescribed error
$\varepsilon>0$ needs width at most $\lceil1/\varepsilon\rceil$
for a linear code of normalized cost at most $3+\varepsilon$. This
bound ignores the program entirely. An optimal code needs a width
that can encode its whole running time. The next statement shows
that even access to exact costs throughout a long initial interval
cannot replace information about the construction.

\begin{proposition}\label{prop:prefix}
Fix a finite field. There is no total computable function $f(n)$
such that two one-symbol instances on $n$ vertices agreeing on their
lengths through width $f(n)$ must have the same answer to finite
attainment. This remains true when each instance has an attaining
spectrum consisting of zero alone or zero together with a final
interval. The two graphs can be required to meet the same interference
bounds as in Theorem~\ref{geom:compiler}.
\end{proposition}
\begin{proof}
Fix a nonhalting instance from Theorem~\ref{ex:exact}. Given another
instance from that construction, add vertices to the smaller graph
until both orders agree. Each added receiver knows all other messages
and its message is known to every other receiver. This changes no
interference bound and preserves all the lengths. For the lower bound
fix the new messages to zero. For the upper bound add their sum to
the first $t$ coordinates of the existing transmission. Each original
receiver can subtract that sum, and each new receiver can subtract
all other contributions.

Compute the lengths of the two padded graphs up to the proposed bound.
If they ever differ, the input program halts. If they agree, the
hypothesis forces nonattainment. This would decide halting.
\end{proof}

\subsection{The complexity of a specified eventual period}

Fix a field $F$. The next consequence distinguishes existence of an
attaining width from determining the pattern after an arbitrarily
long wait. For a positive integer $e$, consider the question whether
the set of attaining widths is nonempty and its indicator has least
eventual period $e$. An eventual period $e$ means equality of the
indicator at $t$ and $t+e$ for all sufficiently large $t$.
We use the class of differences $A\setminus B$ with $A,B$ c.e.,
also called d.c.e.\ sets.

\begin{theorem}\label{prop:joint}
For every fixed $e\ge2$, on graphs with a three-vertex acyclic set, recognition of least eventual period $e$
with nonempty positive spectrum is d.c.e.-complete. Hardness holds on
the one-symbol instances with a first attaining width fixed in advance
and a length function independent of the finite field. Under these
promises deciding whether the natural density of attaining widths is
$1/e$ has the same complexity.
\end{theorem}
\begin{proof}
On the promise, take the monoid of successful widths with zero adjoined.
More generally use the condition $b_F(G,t)\le3t$, which always gives a
monoid. For a nonzero monoid its positive elements have a greatest
common divisor $g$. The residue description in the proof of
Theorem~\ref{ex:spectrum} implies that every sufficiently large
multiple of $g$ occurs. Indeed, modulo the smallest positive element
$m$, the occupied classes form a subgroup of the finite cyclic group,
hence are precisely the multiples of $g$ modulo $m$. Thus the density
is $1/g$ and the least eventual period is $g$. Any eventual period
must carry large multiples of $g$ to multiples of $g$.

A finite set of positive successes having gcd exactly $e$ is a c.e.\
witness. Remove the c.e.\ set of graphs with a positive success
indivisible by $e$. The difference is exactly the desired predicate,
since the gcd of the positive successes is attained on a finite subset.

For hardness let $A,B$ be arbitrary c.e.\ sets. Choose $d=e+1$, so
$d$ and $e$ are coprime. On input $x$ take the period construction
of Theorem~\ref{ex:period} with parameter $d$ and a program that
halts exactly when $x\in A$. Its first positive width is $d$ and
the spectrum is cofinite when the program halts, otherwise exactly
the multiples of $d$. Use a second copy with parameter $e$ and
$x\in B$. In both constructions delay acceptance enough that
all newly added widths exceed $de$.

For the two disjoint graphs add both arcs on every cross pair.
Write the resulting graph as $G_1\vee G_2$. At any fixed width
\[
 b_F(G_1\vee G_2,t)=\max\{b_F(G_1,t),b_F(G_2,t)\}.
\]
Fixing one side to zero proves both lower bounds. For the reverse,
pad both broadcasts to equal length and add them. A receiver knows
the whole other side and subtracts its contribution. Interference
bounds are unchanged. The acyclic-set size is the larger of the
two sizes since every cross pair forms a directed cycle.

Attaining widths are therefore intersected, and the first one is
always $de$. The eventual periods are as follows.
\[
\begin{array}{c|cc}
 & x\notin B & x\in B\\ \hline
 x\notin A & de & d\\
 x\in A & e & 1
\end{array}
\]
The period is $e$ exactly for $x\in A\setminus B$. The density
statement follows from the description by multiples.
\end{proof}

The join argument also permits several independent programs to be
encoded in one period. Take pairwise coprime parameters
$d_1,\ldots,d_r>1$ and delay all acceptances beyond their product.
The first width is the product and the eventual period is the product
over the nonhalting programs. Thus the eventual density determines
their entire finite pattern of halting, although the first attaining
width carries no information about that pattern.

\subsection{Boundaries of the results}

Three questions remain distinct. Can one decide whether an arbitrary
directed graph satisfies $\beta_F(G)\le3$ using a co-c.e.\ test?
The proof of Theorem~\ref{asym:complete} supplies this classification
on a decidable family. The general upper bound from the definition
is $\Pi^0_2$. Can the quantitative comparison at three be obtained for
nonlinear encoders? The reconstruction in Theorem~\ref{geom:compiler}
uses intersections and ranks of actual subspaces. An entropy
approximation alone does not provide those subspaces. Finally, what
happens at the remaining degree boundary? The cases of at most two
interferers or two uses admit short extension-field constructions,
while the hard instances use three interferers and four uses.
An occurrence construction meeting three in both directions would
close this gap for the reductions given here.

\clearpage
\phantomsection\addcontentsline{toc}{section}{References}
\begingroup\small\raggedright

\endgroup
\end{document}